%% file: P019_paper.tex
\documentclass[10pt]{article}
\usepackage{amsmath,amssymb}
\usepackage{hyperref}
\hypersetup{colorlinks,linkcolor=black,citecolor=black,urlcolor=blue}
\hypersetup{pdftitle={When is the Gohberg--Krupnik (1992) lower bound for aI+bH sharp? Exactly when Re(a conj(b)) = 0, for 1.2336... <= p <= 5.2807..., p != 2},pdfauthor={Dave Goel}, pdfsubject={2020 MSC: 42A50, 47A30; 31A05, 65G30}, pdfkeywords={Riesz projection, Hilbert transform, best constants, Gohberg--Krupnik bound, subharmonic minorant, interval arithmetic}}
\input{preamble.tex}

\usepackage{booktabs}
\usepackage{array,placeins}
\usepackage{pgfplots}
\usetikzlibrary{patterns}
\pgfplotsset{compat=1.18}
\numberwithin{equation}{section}
\newcommand{\Pp}{P_{+}}
\newcommand{\Pm}{P_{-}}
\newcommand{\GK}{\mathrm{GK}}
\newcommand{\T}{\mathbb{T}}

\title{When is the Gohberg--Krupnik (1992) lower bound\\ for $aI+bH$ sharp?\\ Exactly when $\operatorname{Re}(a\bar b)=0$, for $1.2336\ldots\le p\le 5.2807\ldots$, $p\ne2$}
\author{Dave Goel\begin{NoHyper}\thanks{\raggedright Expanded version, with further results~\cite{Companion}: \url{https://doi.org/10.5281/zenodo.23732847}}\hphantom{\textsuperscript{\normalfont$\ast$}}\textsuperscript{\normalfont,}\thanks{The Lean 4 proof of the classification: \url{https://github.com/david44hello/paper_gohberg-krupnik-2003-sharpness/tree/v3.90}}\end{NoHyper}}
\date{First version: November 2, 2026. This version: November 23, 2026.}

\begin{document}
\maketitle

\begin{abstract}
Let $P_+$ and $P_-$ be the Riesz projections on the complex space $L^p(\mathbb T)$, $1<p<\infty$, onto the nonnegative and the negative frequencies, and let $H=-i(P_+-P_-)$, so that $aI+bH=\alpha P_++\beta P_-$ with $\alpha=a-ib$ and $\beta=a+ib$.
Gohberg and Krupnik gave a lower bound for $\|aI+bH\|_p$, and Hollenbeck, Kalton and Verbitsky (2003) remarked that it is not sharp in general.
We characterize when it is sharp.
For $p\ne2$ and $\alpha\ne0$ the bound is not sharp whenever the ratio $\beta/\alpha$ is not real, and it is sharp whenever $\beta/\alpha$ is real and nonpositive.
There is an explicitly defined $p_0\approx1.2336026$ such that the bound is sharp for every real ratio exactly when $p_0\le p\le p_0/(p_0-1)$; outside this interval it is not sharp for any real ratio below and sufficiently close to $1$. In terms of the coefficients, for $p_0\le p\le p_0/(p_0-1)\approx5.2807742$ and $p\ne2$ the bound is sharp exactly when $\operatorname{Re}(a\bar b)=0$, that is, when $\alpha=0$ or $\beta/\alpha$ is real.
For $1<p<2$ and each real ratio $\lambda=\beta/\alpha\in(0,1)$ we give an exact criterion: an inequality on the positive real axis, together with the condition that $\lambda$ be smaller than an explicit threshold depending on $p$; the symmetries $\alpha\leftrightarrow\beta$ and $p\leftrightarrow p'$, where $p'=p/(p-1)$, cover the remaining real ratios and exponents. For $1<p<p_0$ the bound is sharp for all $\lambda$ near $0$, and on a band of intermediate ratios the outcome of the criterion is known only in part.
The cases of $H$ itself, of a single projection and of $p=2$ are classical. We do not determine the norm where the bound is not sharp.
The proof is computer-assisted and uses rigorous interval arithmetic on compact domains.
The classification has also been proved in the Lean proof assistant, with the interval computations and two cited theorems (the Hollenbeck--Verbitsky norm of $P_+$ and Cole's theorem) taken as given.
\par\smallskip\noindent\textit{2020 Mathematics Subject Classification.} Primary 42A50, 47A30; Secondary 31A05, 65G30.
\par\noindent\textit{Key words.} Riesz projection, Hilbert transform, best constants, Gohberg--Krupnik bound, subharmonic minorant, interval arithmetic.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $\Pp$ and $\Pm$ be the Riesz projections on the complex Lebesgue space $L^p(\T)$ of the circle with normalized angular measure, $1<p<\infty$: the projection $\Pp$ retains the Fourier frequencies $n\ge0$, including the constants, and $\Pm=I-\Pp$ retains the frequencies $n<0$. With $H=-i(\Pp-\Pm)$, every operator $aI+bH$ with complex coefficients is a combination of the two projections,
\[ aI+bH=\alpha\Pp+\beta\Pm,\qquad \alpha=a-ib,\quad \beta=a+ib. \]
Our $H$ maps the constant $1$ to $-i$, whereas the usual conjugate-function operator $H_0$ annihilates constants; Lemma~\ref{lem:normcorrespondence} shows that the norm of $aI+bH$ is the same under both conventions and on the real line.
Gohberg and Krupnik proved the lower bound
\[ \|\alpha\Pp+\beta\Pm\|_p\ \ge\ \GK_p(\alpha,\beta):=\left\|\begin{pmatrix}\alpha&(\beta-\alpha)\cot(\pi/p)\\0&\beta\end{pmatrix}\right\|_{\ell^2\to\ell^2}; \]
see \cite{GK} and \cite[(1.8)]{HKV}, where it is stated on $L^p(\mathbb R)$ and the matrix norm is written out explicitly; Lemma~\ref{lem:normcorrespondence} transfers it to the circle. The bound holds with equality in the classical cases: for $H$ itself, whose norm was found by Pichorides~\cite{Pich} and, independently, by Cole (see~\cite{Gamelin}); for a single projection, whose norm $1/\sin(\pi/p)$ was conjectured by Gohberg and Krupnik and found by Hollenbeck and Verbitsky~\cite{HV}; and for $p=2$, where orthogonality gives $\|\alpha\Pp+\beta\Pm\|_2=\max(|\alpha|,|\beta|)$. Hollenbeck, Kalton and Verbitsky~\cite[p.~240]{HKV} write that the bound was believed to be sharp for all complex $a,b$ and that in general it is not; they do not determine the set of complex $a,b$ for which it fails, and for real $a,b$ they determine the exact norm \cite[Theorem~4.1]{HKV}. We call the bound \emph{sharp} if equality holds and \emph{not sharp} otherwise. Theorem~\ref{thm:classification} below characterizes when each case occurs.

\par For $\alpha\ne0$, homogeneity gives $\|\alpha\Pp+\beta\Pm\|_p=|\alpha|N_p(\beta/\alpha)$, where $N_p(\rho):=\|\Pp+\rho\Pm\|_{L^p(\T)\to L^p(\T)}$, and correspondingly we write $\GK_p(\rho):=\GK_p(1,\rho)$. Throughout, $p'=p/(p-1)$, $q=p/2$ and $\theta_0=\pi/p$. The isometry $Uf(e^{it})=e^{-it}f(e^{-it})$ interchanges $\Pp$ and $\Pm$, because it sends frequency $n$ to $-n-1$; the conjugate-linear isometry $Jf(e^{it})=\overline{f(e^{-it})}$ preserves both frequency spaces and conjugates scalar coefficients; and both projections are self-adjoint for the sesquilinear $L^p$--$L^{p'}$ pairing $\langle f,g\rangle=\int_{\T}f\bar g\,dt/(2\pi)$. Consequently
\[
N_p(\rho)=N_p(\bar\rho),\qquad N_p(\rho)=|\rho|N_p(1/\rho)\ (\rho\ne0),\qquad N_p(\rho)=N_{p'}(\bar\rho).
\]
Together with the corresponding symmetries of $\GK_p$ in Section~\ref{subsec:GK}, these identities reduce the question to $|\rho|\le1$ and $1<p<2$; for $\rho=1$ both sides equal $1$. If $\alpha=0$, the norm is $|\beta|/\sin(\pi/p)$, since $U$ conjugates $\Pm$ isometrically to $\Pp$ and $\|\Pp\|_p=1/\sin(\pi/p)$~\cite{HV}; so the bound is sharp. When the ratio $\rho$ is real we write it as~$\lambda$. In the table below, $p_0\approx1.2336026$ is the exponent defined before Theorem~\ref{thm:classification}, $p_0'=p_0/(p_0-1)$, and $\tau(p)$ is the threshold of \cite[Theorem~5.5]{HKV} recalled under \emph{Relation to other work} below.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.43\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}}
\toprule
\textbf{Best result before this paper} & \textbf{New result} \\
\midrule
norms of $H$~\cite{Pich,Gamelin} and $P_+$~\cite{HV}; \cite{HKV} (2003): not sharp in general & for $p_0 \le p \le p_0'$, $p \ne 2$: $N_p(\rho) = \GK_p(\rho) \iff \rho\in\mathbb{R}$; for $p<p_0$ or $p>p_0'$, the bound is not sharp for real ratios $\lambda<1$ sufficiently close to $1$ \\
\cite{HKV} found the exact norms for real $a,b$ ($|\rho|=1$) & $N_p(\rho) > \GK_p(\rho)$ for every non-real $\rho$, $p \ne 2$ \\
$\lambda = -1$ \cite{Pich} (1972) and $\lambda = 0$ \cite{HV} (2000) are classical endpoints & $N_p(\lambda) = \GK_p(\lambda)$ for every real $\lambda\le0$ \\
\cite[Theorem~5.5]{HKV} found the threshold $\tau(p)$ of a related inequality for real-valued functions & $\lambda \in (0,1)$, $1<p<2$: $N_p(\lambda) = \GK_p(\lambda) \iff$ two explicit conditions \\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Results.}
\begin{itemize}
\item \textbf{Classification.} Theorem~\ref{thm:classification} characterizes, for all complex $\alpha,\beta$ and all $1<p<\infty$, when the bound is sharp, a question not settled in \cite{HKV}.
\item \textbf{Non-real ratios.} For $p\ne2$ the inequality $N_p(\rho)\ge\GK_p(\rho)$ is strict for every non-real ratio (Theorem~\ref{thm:A}). These include the ratios of all real pairs $a,b$ with $ab\ne0$ ($|\rho|=1$, $\rho\ne\pm1$); for these \cite{HKV} found the exact norm but did not say at which of them it exceeds the bound.
\item \textbf{Nonpositive ratios.} The bound is sharp for every real $\lambda\le0$: Theorem~\ref{thm:C1} treats $-1\le\lambda\le0$, recovering the classical values at $\lambda=-1$ \cite{Pich} and $\lambda=0$ \cite{HV}, and $\lambda<-1$ follows by reciprocal symmetry.
\item \textbf{Positive ratios.} Theorem~\ref{thm:Cstar} gives an exact criterion for each $\lambda\in(0,1)$, and Theorem~\ref{thm:B} gives the exponents for which the bound is sharp for every real ratio; for real-valued functions, \cite[Theorem~5.5]{HKV} found a related threshold.
\end{itemize}

Figure~\ref{fig:disk} compares Theorem~\ref{thm:classification}, for one exponent, with what was known before this paper.

\begin{figure}[t]
\centering
\input{fig_disk.tex}
\caption{The disc $|\rho|\le1$ of ratios; the other ratios reduce to it by $N_p(\rho)=|\rho|N_p(1/\rho)$. Left: what was known before this paper, for any $p\ne2$: the ratios $\rho=-1$~\cite{Pich,Gamelin}, $\rho=0$~\cite{HV} and $\rho=1$, where the bound is sharp, and the circle $|\rho|=1$ of real $a,b$, where \cite[Theorem~4.1]{HKV} found the exact norm but did not say at which of these ratios it exceeds the bound. A question mark marks the ratios at which sharpness was not known before this paper (left) and the band in which it is still known only in part (right). Right: Theorem~\ref{thm:classification} for $p=1.1$. For every non-real $\rho$, and for real $\lambda$ with $\lambda_{\mathrm{loc}}(1.1)\le\lambda<1$ ($\lambda_{\mathrm{loc}}(1.1)=0.513\ldots$), the bound is not sharp; it is sharp for $-1\le\lambda\le\lambda_1(1.1)$ and for $\lambda=1$; the hatched piece of the real axis is the band of Figure~\ref{fig:regions} at $p=1.1$. The value $\lambda_1(1.1)\approx0.389$, defined in Section~\ref{subsec:second}, was computed numerically. For $p_0\le p\le p_0'$, $p\ne2$, the bound is sharp on the whole segment $[-1,1]$.}\label{fig:disk}
\end{figure}

The criterion for $0<\lambda<1$ involves a constant $K$ and a threshold $\lambda_{\mathrm{loc}}(p)$, which come from the slope and the second variation at $\theta_0$ of an obstacle described after Theorem~\ref{thm:classification}. A number $\Omega(p)$ controls the first condition below as $\lambda\uparrow1$ (Proposition~\ref{prop:F}). For $1<p<2$ put $s_0=\sin\theta_0$, $c_0=-\cos\theta_0>0$ and $A=(1-s_0)/(2s_0)$. Let $s_*$ be the unique root in $(0,1)$ of $(2q-1)s^2+(1-q+2qA)s-qA=0$, and put
\[ \Omega(p)=p\frac{A+s_*}{(s_*(1-s_*))^q}-2^q s_0^{p-2}c_0^{1-q} . \]
For $0<\lambda<1$ let $C=\GK_p(\lambda)$ and $K=2(1-\lambda)C s_0^{p-2}c_0^{1-q}(C^2+\lambda)^{q-1}$. Put $T(p)=s_0^2(pp'/4-1-c_0^2)/c_0^4$ and
\[ \lambda_{\mathrm{loc}}(p)=\begin{cases}(1-\sqrt{T(p)})/(1+\sqrt{T(p)}),&T(p)>0,\\1,&T(p)\le0.\end{cases} \]
The two conditions of the criterion are
\begin{equation}\label{eq:introcrit} C^p(1+x)^p-(1+\lambda x)^p\ge Kx^q\quad\hbox{for every }x>0,\qquad \lambda<\lambda_{\mathrm{loc}}(p). \end{equation}
The first condition is the restriction to $z=x>0$ of the inequality
\[ C^p |1 + z|^p - |1 + \lambda z|^p - K \operatorname{Re} z^q \ \ge\ 0 \qquad (z \in \mathbb{C}), \]
with the principal branch of $z^q$. Proposition~\ref{prop:Q}, where this inequality is labeled $(*)$, shows that it is equivalent to sharpness for these $\lambda$. We call the first condition in \eqref{eq:introcrit} the \emph{positive-axis test}; when $\Omega(p)<0$ it fails for all $\lambda$ sufficiently close to $1$ (Proposition~\ref{prop:F}). Let $p_c\approx1.213490304$ be the unique zero in $(1,2)$ of $pp'-4(1+\cos^2(\pi/p))$ (Lemma~\ref{lem:Pc}). Then $T(p)>0$ exactly for $1<p<p_c$.

Propositions~\ref{prop:F} and~\ref{prop:strip} show that $\Omega$ has exactly one zero $p_0\approx1.2336026$ in $(1,1.268]$, with $\Omega<0$ on $(1,p_0)$ and $\Omega>0$ on $(p_0,1.268]$. Since the bound is sharp for every real ratio when $3-\sqrt3\le p<2$ (Section~\ref{subsec:proofsC1B}) and $3-\sqrt3<1.268$, the sign of $\Omega$ beyond $1.268$ is not needed.

\begin{theorem}{Sharpness classification}{classification}
Let $1<p<\infty$ and $p_0'=p_0/(p_0-1)$.
\par(a) If $p\ne2$ and $\rho\notin\mathbb R$, then $N_p(\rho)>\GK_p(\rho)$.
\par(b) If $\lambda\le0$ is real, then $N_p(\lambda)=\GK_p(\lambda)$.
\par(c) The equality $N_p(\lambda)=\GK_p(\lambda)$ holds for every real $\lambda$ if and only if $p_0\le p\le p_0'$. If $p<p_0$ or $p>p_0'$, then $N_p(\lambda)>\GK_p(\lambda)$ for every $\lambda<1$ sufficiently close to $1$.
\par(d) If $1<p<2$ and $0<\lambda<1$, then $N_p(\lambda)=\GK_p(\lambda)$ if and only if both conditions in \eqref{eq:introcrit} hold.
\end{theorem}
\noindent Parts~(a), (b) and~(c) are proved as Theorem~\ref{thm:A}, Theorem~\ref{thm:C1} (with the reciprocal symmetry for $\lambda<-1$) and Theorem~\ref{thm:B}(a),(b), respectively, and part~(d) as Theorem~\ref{thm:Cstar}; for $p>2$ part~(d) applies with $p'$ in place of $p$, since $N_p(\lambda)=N_{p'}(\lambda)$ and $\GK_p=\GK_{p'}$. Ratios $\lambda>1$ reduce to $1/\lambda$ by the reciprocal symmetries above, and the bound is sharp for $\lambda=1$, for $p=2$ and for $\alpha=0$. In terms of $a$ and $b$: for $\alpha\ne0$ the ratio $\beta/\alpha$ is real exactly when $\operatorname{Re}(a\bar b)=0$, because $\beta\bar\alpha=(a+ib)(\bar a+i\bar b)$ has imaginary part $2\operatorname{Re}(a\bar b)$. If $\alpha=0$, then $a=ib$ and $\operatorname{Re}(a\bar b)=0$ as well. Hence, by Theorem~\ref{thm:B}(c), for $p_0\le p\le p_0'$ and $p\ne2$ the bound is sharp exactly when $\operatorname{Re}(a\bar b)=0$.

When $1<p<p_c$ we have $\lambda_{\mathrm{loc}}(p)<1$, so the second condition of \eqref{eq:introcrit} is not automatic. Proposition~\ref{prop:edge} shows that the positive-axis test already fails at $\lambda=\lambda_{\mathrm{loc}}(p)$, and we do not know whether the second condition is ever needed in this range. When $p_c\le p<p_0$ the second condition is automatic, so sharpness is equivalent to the positive-axis test, and the test fails for $\lambda$ close to $1$. In both ranges let $(0,\lambda_1(p)]$ be the largest interval of the form $(0,\lambda]$ on which the positive-axis test holds (Section~\ref{subsec:second}); then $\lambda_1(p)<1$, and $\lambda_1(p)<\lambda_{\mathrm{loc}}(p)$ when $p<p_c$ (Propositions~\ref{prop:F} and~\ref{prop:edge}). So the bound is sharp for $0<\lambda\le\lambda_1(p)$, and we do not know whether the set of ratios in $(0,1)$ at which the bound is sharp is exactly this interval. When $p_0\le p<2$ the bound is sharp for every real ratio. Figure~\ref{fig:regions} shows these ranges and the two curves.

The proofs rest on a reduction to an obstacle problem. Write $f=z+\bar w$ with $z$ and $w$ analytic. Up to the positive factor $|zw|^q$, the integrand of $\int_{\T}\bigl(C^p|f|^p-|\Pp f+\rho\Pm f|^p\bigr)\,d\theta/(2\pi)$ then depends only on $\log(|z|/|w|)$ and on the angle $\arg(zw)$, and minimizing over the first variable gives an obstacle $m_C(t)$. By Cole's theorem in the form \cite[Theorem~2.1]{HKV} and a plurisubharmonic argument (Theorem~\ref{thm:R}), $N_p(\rho)\le C$ holds if and only if some $q$-subtrigonometric function, that is, a $2\pi$-periodic $\varphi$ for which $|\zeta|^q\varphi(\arg\zeta)$ is subharmonic, lies below $m_C$. Such a function $\varphi$ satisfies the arch inequality $\varphi(t)+\varphi(t+2\pi/p)\ge0$ \cite[Proposition~3.4(1)]{HKV}. At $C=\GK_p(\rho)$ the obstacle vanishes at two angles $2\pi/p$ apart, so a function below it satisfies the arch inequality with equality there. For a non-real ratio the two contact slopes do not balance. Moving both angles slightly then makes the sum of the obstacle values negative, and no $q$-subtrigonometric function can lie below $m_C$ (Theorem~\ref{thm:A}).

\begin{figure}[t]
\centering
\input{fig_regions_pair.tex}
\caption{Sharpness of the bound for real ratios $0<\lambda<1$, shown for $1<p<1.3$. Left: before this paper, to our knowledge, no ratio $0<\lambda<1$ had been settled for $p\ne2$. Right: Theorem~\ref{thm:classification}. The bound is sharp on and below the lower curve $\lambda=\lambda_1(p)$, defined for $p<p_0$ (Section~\ref{subsec:second}), and for every $\lambda$ when $p_0\le p<2$. For $p<p_c$ it is not sharp on and above the upper curve $\lambda=\lambda_{\mathrm{loc}}(p)$; this curve reaches $\lambda=1$ at $p=p_c$. In the hatched band the criterion of Theorem~\ref{thm:classification}(d) still applies to each $\lambda$, but its outcome is known only in part; for example, when $p_c\le p<p_0$ the bound is not sharp for any $\lambda<1$ sufficiently close to $1$ (Theorem~\ref{thm:classification}(c)). We do not know whether it is sharp anywhere in the band. The upper curve is the closed form for $\lambda_{\mathrm{loc}}$; the lower curve was computed numerically, for illustration only, and the proofs do not use it.}\label{fig:regions}
\end{figure}

\par For real ratios, symmetry cancels this first-order obstruction. The two contact zeros then force a $q$-subtrigonometric function below the obstacle to be a cosine on the arch between them. Its slope at the contact fixes the coefficient $K$ of~\eqref{eq:K}, and trigonometric convexity shows that such a function exists if and only if $K\cos(q|t|)\le m_C(t)$, $C=\GK_p(\lambda)$, on the whole circle. This reduces sharpness to the pointwise inequality $(*)$ in one complex variable (Proposition~\ref{prop:Q}). Strict inequality for real ratios can come from the second-order term at the contact angle: along a smooth branch of radial critical points the obstacle has a local upper bound, and when $\lambda>\lambda_{\mathrm{loc}}(p)$ this bound violates the arch inequality near the contact angles (Theorem~\ref{thm:L}). It can also come from failure of the positive-axis test. Evaluated at a suitable point as $\lambda\uparrow1$, the test has a leading term with the sign of $\Omega(p)$, so it fails near $1$ when $\Omega(p)<0$ (Proposition~\ref{prop:F}); a separate estimate shows that it also fails at $\lambda=\lambda_{\mathrm{loc}}(p)<1$ (Proposition~\ref{prop:edge}). Figure~\ref{fig:obstacle} shows the obstacle and the cosine for one ratio at two exponents.

\begin{figure}[t]
\centering
\input{fig_obstacle.tex}
\caption{Proposition~\ref{prop:Q} at the ratio $\lambda=0.7$, for two exponents. Green: the obstacle lies above the cosine; red: the cosine lies above the obstacle. Top row: the obstacle and the cosine, both divided by $K$, that is, $m_{\GK}(t)/K$ (solid) and $\cos(q|t|)$ (dashed), $q=p/2$, over the whole width $-\pi\le t\le\pi$. Bottom row: their difference $(m_{\GK}(t)-K\cos(q|t|))/K$. In the top row, both curves vanish at the contact angles $t=\pm\pi/p$ (dotted lines), and their slopes agree there (Section~\ref{subsec:contact}). By Proposition~\ref{prop:Q}, the bound is sharp exactly when $m_{\GK}(t)\ge K\cos(q|t|)$ for every $t$. Left: $p=1.5$, where the bound is sharp for every real ratio (Theorem~\ref{thm:B}(a)). Right: $p=1.1$; since $0.7>\lambda_{\mathrm{loc}}(1.1)=0.513\ldots$, the bound is not sharp (Theorem~\ref{thm:L}). In the computed curves of this panel the cosine lies above the obstacle on almost the whole circle, including $t=0$, where the comparison of $m_{\GK}(0)$ with $K$ is the positive-axis test (Theorem~\ref{thm:Cstar}). The curves were computed numerically, for illustration only, and the proofs do not use them.}\label{fig:obstacle}
\end{figure}

\par To prove sufficiency we establish $(*)$ by a critical-point analysis in the spirit of the proof of \cite[Lemma~2.4]{HV}. After the M\"obius change of variable $w=(1+\lambda z)/(1+z)$, the left side of $(*)$ equals, up to a positive factor, $(1-\lambda)^p(C^p-|w|^p)-K\operatorname{Re}Q^q$ with $Q=(w-\lambda)(1-\bar w)$. On a circle $|w|=\mathrm{const}$ the first term is constant and $Q$ runs over an ellipse, so minimizing over the circle means maximizing $\operatorname{Re}Q^q$ over that ellipse. The interior critical points form one explicit curve, together with its inversion images when $\lambda>0$. Along the curve the derivative of the quotient of the left side of $(*)$ by $|1+z|^p$ has the sign of $K-K_f$, where the function $K_f$ does not involve $C$ or $K$, and $K_f=K$ at the contact angle $\theta_0$. If $K_f$ decreases throughout, this quotient has its only minimum at $\theta_0$, where it vanishes. If $K_f$ first increases and then decreases, and $K_f'(\theta_0)<0$, which is what $\lambda<\lambda_{\mathrm{loc}}(p)$ gives, then the only other possible minimum is the end of the curve on the positive real axis, which the positive-axis test controls. This gives Theorem~\ref{thm:Cstar}.
\par For $\lambda\le0$, and for every $\lambda\in(-1,1)$ when $3-\sqrt3\le p<2$, the function $K_f$ is strictly decreasing; the second case uses the product formula for the sine. For $p<4/3$ a power series with positive coefficients shows that $K_f$ has at most one turning point. Since $3-\sqrt3<4/3$, these two ranges of $p$ cover $(1,2)$ (Section~\ref{sec:monotone}). For the exponent range of Theorem~\ref{thm:B} it remains to prove that the positive-axis test holds for every $\lambda\in(0,1)$ when $p_0\le p<3-\sqrt3$. This step uses interval arithmetic, with analytic bounds at the endpoints and in the tails (Section~\ref{sec:strip}). It is delicate at $p=p_0$ as $\lambda\to1$, where the leading term of the test vanishes, and there we expand in $\eta=-\log\lambda$. Interval arithmetic, again with analytic bounds at the ends of the ranges, also proves the signs of $\Omega$, the enclosure of $p_c$ and strict inequality at the local threshold, including the range just below $p_c$; Appendix~\ref{app:certificates} (Table~\ref{tab:verification}) lists all domains.

\paragraph{Relation to other work.} For $1<p<2$, \cite[Theorem~5.5]{HKV} determines the number $\tau(p)\in(0,1)$ such that, for real-valued $u$ and $v=H_0u$, \[ \|(u^2+t^2v^2)^{1/2}\|_p\le(1+t^2\tan^2(\pi/(2p)))^{1/2}\|u\|_p \] holds for all $u$ when $\tau(p)\le t\le1$ and fails for some $u$ when $0<t<\tau(p)$. For real mean-zero $u$, put $\lambda=(1-t)/(1+t)$; then $u+itv=(1+t)(\Pp+\lambda\Pm)u$. On this subspace the constant in the displayed inequality becomes, after division by $1+t$, $(1+t^2\tan^2(\pi/(2p)))^{1/2}/(1+t)$, whereas our criterion compares the norm on all complex inputs with $\GK_p(\lambda)$. For example, at $t=1$, that is, $\lambda=0$, the normalized constant is $1/(2\cos(\pi/(2p)))=\sin(\pi/(2p))\,\GK_p(0)$, strictly smaller than $\GK_p(0)=1/\sin(\pi/p)$.
\par Ding, Grafakos and Zhu~\cite{DGZ} give a direct proof on the real line of the norm formula for real coefficients. For real $a,b$, Long~\cite{Long} shows that the completely bounded norm of $aI+bH$ on $L^p(\mathbb R)$ equals the norm found in~\cite{HKV}, and notes in \cite[Remark~8.9]{Long} that this formula does not extend to arbitrary complex coefficients (see also \cite[Remark~1.8]{Long}).

An expanded version of this paper, with further results, is posted on Zenodo~\cite{Companion}.

\input{norm_correspondence.tex}

\section{The Gohberg--Krupnik bound and the obstacle problem}
This section records the symmetries of $\GK_p$ (Section~\ref{subsec:GK}), reduces the inequality $N_p(\rho)\le C$ to an obstacle problem (Theorem~\ref{thm:R}), and proves a chord inequality (Lemma~\ref{lem:chord}); Sections~3 and~4 use the last two.

\input{sec2_obstacle.tex}

\section{Strict inequality for non-real ratios}
\input{sec3_nonreal.tex}

\section{Real ratios: the criterion and strict inequality}\label{sec:real}
This section proves the one-variable criterion (Proposition~\ref{prop:Q}), on which Section~5 rests, and three strict inequalities for positive ratios: near $\lambda=1$ when $\Omega(p)<0$ (Proposition~\ref{prop:F}), for $\lambda>\lambda_{\mathrm{loc}}(p)$ (Theorem~\ref{thm:L}) and at $\lambda=\lambda_{\mathrm{loc}}(p)$ (Proposition~\ref{prop:edge}). Throughout, the ratio is real and is denoted by $\lambda\in[-1,1)$, and, unless stated otherwise, $1<p<2$. From now on the letter $\rho$ denotes a modulus $|w|$ of $w=(\zeta+\lambda)/(\zeta+1)$ (in particular a point of $(\lambda,1)$ when $\zeta>0$), not a ratio. Powers are principal ($-\pi<\arg z\le\pi$), so $\operatorname{Re}z^q=|z|^q\cos(q\arg z)$ is continuous on $\mathbb C$, with value $0$ at $z=0$.
\input{sec4a_criterion.tex}

\subsection{Strict inequality at second order and the local threshold}\label{subsec:second}
\input{sec4b_failure.tex}

\section{Sharpness for real ratios}
By Proposition~\ref{prop:Q}, sharpness for a ratio $\lambda\in[-1,1)$ is equivalent to the inequality $(*)$, and in this section we prove $(*)$ in the cases, with $1<p<2$, where Theorems~\ref{thm:C1}--\ref{thm:Cstar} assert sharpness. Sections~\ref{subsec:mobius}--\ref{subsec:proofsC1B} prove Theorem~\ref{thm:C1} and the case $3-\sqrt3\le p<2$ of Theorem~\ref{thm:B}(a), Section~\ref{subsec:Cstar} proves Theorem~\ref{thm:Cstar}, and Section~\ref{sec:strip} treats the remaining exponents $p_0\le p<3-\sqrt3$; part~(b) of Theorem~\ref{thm:B} is Proposition~\ref{prop:F}.
\begin{theorem}{Sharpness for nonpositive ratios}{C1}
For every $1 < p < \infty$ and every $\lambda \in [-1, 0]$, $\|\Pp + \lambda \Pm\|_p = \GK_p(\lambda)$. For $1 < p < 2$ equality in $(*)$
holds only at $z = e^{\pm i \pi/p}/r_*$, with $r_*$ the contact modulus of Lemma~\ref{lem:E}.
\end{theorem}
\begin{theorem}{The exponent range for all real ratios}{B}
Let $p_0$ and $p_0'$ be as in Theorem~\ref{thm:classification} ($p_0\approx1.2336026$, $p_0'\approx5.2807742$).
\par(a) If $p_0 \le p \le p_0'$, then $\|\Pp + \lambda \Pm\|_p = \GK_p(\lambda)$ for every $\lambda \in \mathbb{R}$.
\par(b) If $p < p_0$ or $p > p_0'$, then $\|\Pp + \lambda \Pm\|_p > \GK_p(\lambda)$ for every $\lambda < 1$ sufficiently close to $1$.
\par(c) If $p_0 \le p \le p_0'$, $p \ne 2$ and $\alpha\ne0$, then $\|\alpha\Pp + \beta\Pm\|_p = \GK_p(\alpha, \beta)$ if and only if $\beta/\alpha \in \mathbb{R}$. If $\alpha=0$, the bound is always sharp.
\end{theorem}
\begin{theorem}{An exact positive-ratio criterion}{Cstar}
Let $1 < p < 2$ and $0 < \lambda < 1$. Then $\|\Pp + \lambda \Pm\|_p = \GK_p(\lambda)$ if and only if $m_{\GK}(0) \ge K$ (the first condition in \eqref{eq:introcrit}) and
$\lambda < \lambda_{\mathrm{loc}}(p)$, where $\lambda_{\mathrm{loc}}$ is the threshold defined in Section~\ref{sec:intro} (see Theorem~\ref{thm:L} and Lemma~\ref{lem:Pc}; so $\lambda_{\mathrm{loc}} = 1$ for $p \ge p_c$).
\end{theorem}

\input{sec5_sharp_inequality.tex}

\input{sec5d_monotone.tex}

\input{sec5e_cstar.tex}

\input{sec5f_strip.tex}

\appendix
\section{\texorpdfstring{An estimate near the endpoint $p=1$}{An estimate near the endpoint p=1}}\label{app:endpoint}
This appendix proves the estimate used in case~(b) of the proof of Proposition~\ref{prop:edge}.
\input{endpoint_estimate.tex}
\input{calculation_certificates.tex}

\FloatBarrier\par\bigskip\noindent\begin{minipage}{\linewidth}\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue with Google's Gemini, Anthropic's Claude and OpenAI's ChatGPT. The author takes full responsibility for the paper.\par\end{minipage}\par

\end{document}

%% file: preamble.tex
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsthm}
\usepackage{geometry}
\theoremstyle{plain}
\newtheorem{journaltheorem}{Theorem}[section]
\newtheorem{journallemma}[journaltheorem]{Lemma}
\newtheorem{journalproposition}[journaltheorem]{Proposition}
\newtheorem{journalcorollary}[journaltheorem]{Corollary}
\theoremstyle{definition}
\newtheorem{journaldefinition}[journaltheorem]{Definition}
\newenvironment{theorem}[2]{\begin{journaltheorem}[#1]\label{thm:#2}}{\end{journaltheorem}}
\newenvironment{lemma}[2]{\begin{journallemma}[#1]\label{lem:#2}}{\end{journallemma}}
\newenvironment{proposition}[2]{\begin{journalproposition}[#1]\label{prop:#2}}{\end{journalproposition}}
\newenvironment{corollary}[2]{\begin{journalcorollary}[#1]\label{cor:#2}}{\end{journalcorollary}}
\newenvironment{definition}[2]{\begin{journaldefinition}[#1]\label{def:#2}}{\end{journaldefinition}}
\newenvironment{remark}[1][Remark]{\par\smallskip\noindent\textit{#1.}\ }{\par\smallskip}

%% file: fig_disk.tex
\begin{tikzpicture}[scale=1.9, baseline={(0,1.42)}]
\node[font=\small] at (0,1.42) {before this paper};
\draw[->, black!50] (-1.2,0) -- (1.3,0) node[right, font=\scriptsize] {$\mathrm{Re}\,\rho$};
\draw[->, black!50] (0,-1.15) -- (0,1.2) node[right, font=\scriptsize] {$\mathrm{Im}\,\rho$};
\fill[black!8] (0,0) circle (1);
\fill[pattern=north east lines, pattern color=black!45] (0,0) circle (1);
\draw[black, line width=1.2pt] (0,0) circle (1);
\filldraw[fill=green!55!black, draw=black] (-1.0000,0) circle (0.05);
\filldraw[fill=green!55!black, draw=black] (0.0000,0) circle (0.05);
\filldraw[fill=green!55!black, draw=black] (1.0000,0) circle (0.05);
\node[font=\scriptsize, below left] at (-1,0) {\cite{Pich,Gamelin}};
\node[font=\scriptsize, below right] at (0,0) {\cite{HV}};
\node[font=\scriptsize, align=center, fill=white, inner sep=1pt] at (0.48,0.45) {?};
\node[font=\scriptsize, align=left] at (0.95,-1.12) {$|\rho|=1$: \cite{HKV}};
\end{tikzpicture}
\hspace{0.8cm}
\begin{tikzpicture}[scale=1.9, baseline={(0,1.42)}]
\node[font=\small] at (0,1.42) {this paper (Theorem~\ref{thm:classification}), $p=1.1$};
\draw[->, black!50] (-1.2,0) -- (1.3,0) node[right, font=\scriptsize] {$\mathrm{Re}\,\rho$};
\draw[->, black!50] (0,-1.15) -- (0,1.2) node[right, font=\scriptsize] {$\mathrm{Im}\,\rho$};
\fill[red!30] (0,0) circle (1);
\draw[red!70!black, line width=1.2pt, dashed] (0,0) circle (1);
\node[font=\scriptsize, align=center] at (-0.3,-0.5) {not sharp};
\draw[green!50!black, line width=2.6pt] (-1.0000,0) -- (0.3888,0);
\fill[white] (0.3888,-0.05) rectangle (0.5133,0.05);
\fill[pattern=north east lines, pattern color=black!45] (0.3888,-0.05) rectangle (0.5133,0.05);
\draw[red!70!black, dashed, line width=2.6pt] (0.5133,0) -- (1.0000,0);
\filldraw[fill=green!55!black, draw=black] (-1.0000,0) circle (0.05);
\filldraw[fill=green!55!black, draw=black] (1.0000,0) circle (0.05);
\node[font=\scriptsize, fill=white, inner sep=1pt] (sh) at (-0.45,0.45) {sharp};
\draw[black!70] (sh) -- (-0.45,0.03);
\draw[black!70] (0.4510,0.07) -- (0.55,0.42) node[above, font=\scriptsize, fill=white, inner sep=1pt] {?};
\end{tikzpicture}

%% file: fig_regions_pair.tex
\begin{tikzpicture}[baseline]
\begin{axis}[scale only axis, width=0.36\textwidth, height=0.27\textwidth, xmin=1, xmax=1.3, ymin=0, ymax=1,
  xlabel={$p$}, ylabel={$\lambda$}, ylabel style={rotate=-90, at={(axis description cs:-0.08,0.75)}, anchor=center}, xlabel style={yshift=1.4ex}, xtick={1,1.1,1.2,1.3},
  ytick={0,0.5,1}, xticklabel style={/pgf/number format/fixed, /pgf/number format/precision=1},
  title={\small before this paper}, axis on top]
\fill[black!8] (axis cs:1,0) rectangle (axis cs:1.3,1);
\fill[pattern=north east lines, pattern color=black!45] (axis cs:1,0) rectangle (axis cs:1.3,1);
\node[fill=white, inner sep=1.5pt] at (axis cs:1.15,0.5) {?};
\end{axis}
\end{tikzpicture}
\hfill
\begin{tikzpicture}[baseline]
\begin{axis}[scale only axis, width=0.36\textwidth, height=0.27\textwidth, title={\small this paper (Theorem~\ref{thm:classification})}, xmin=1, xmax=1.3, ymin=0, ymax=1,
  xlabel={$p$}, ylabel={$\lambda$}, ylabel style={rotate=-90, at={(axis description cs:-0.08,0.75)}, anchor=center}, xlabel style={yshift=1.4ex}, xtick={1,1.1,1.3}, ytick={0,0.5,1},
  xticklabel style={/pgf/number format/fixed, /pgf/number format/precision=1},
  extra x ticks={1.213490304,1.2336026}, extra x tick labels={$p_c\vphantom{p_0}$,$\;\;p_0$},
  extra x tick style={grid=major, major grid style={densely dashed, black!60}, tick label style={yshift=-1.2ex}},
  axis on top, clip=true]
\fill[black!8] (axis cs:1,0) rectangle (axis cs:1.2336026,1);
\fill[pattern=north east lines, pattern color=black!45] (axis cs:1,0) rectangle (axis cs:1.2336026,1);
\addplot[fill=green!30, draw=none] coordinates {(1.00020,0.00000) (1.00020,0.67482) (1.00050,0.64175) (1.00100,0.61252) (1.00200,0.57915) (1.00300,0.55759) (1.00400,0.54137) (1.00500,0.52828) (1.01000,0.48527) (1.01500,0.45912) (1.02000,0.44070) (1.02500,0.42686) (1.03000,0.41610) (1.03500,0.40759) (1.04000,0.40080) (1.04500,0.39540) (1.05000,0.39114) (1.05500,0.38787) (1.06000,0.38544) (1.06500,0.38377) (1.07000,0.38278) (1.07500,0.38241) (1.08000,0.38263) (1.08500,0.38339) (1.09000,0.38468) (1.09500,0.38648) (1.10000,0.38877) (1.10500,0.39156) (1.11000,0.39483) (1.11500,0.39860) (1.12000,0.40287) (1.12500,0.40766) (1.13000,0.41298) (1.13500,0.41887) (1.14000,0.42534) (1.14500,0.43243) (1.15000,0.44020) (1.15500,0.44868) (1.16000,0.45796) (1.16500,0.46810) (1.17000,0.47919) (1.17500,0.49136) (1.18000,0.50475) (1.18500,0.51953) (1.19000,0.53595) (1.19500,0.55429) (1.20000,0.57498) (1.20500,0.59859) (1.21000,0.62596) (1.21500,0.65845) (1.22000,0.69839) (1.22500,0.75070) (1.22700,0.77752) (1.22900,0.81020) (1.23100,0.85339) (1.23200,0.88293) (1.23300,0.92643) (1.23350,0.96895) (1.23360,0.96895) (1.23360,1.00000) (1.30000,1.00000) (1.30000,0.00000)} -- cycle;
\addplot[fill=red!30, draw=none] coordinates {(1.00000,1.00000) (1.00001,0.99097) (1.00003,0.98202) (1.00008,0.97316) (1.00013,0.96438) (1.00021,0.95568) (1.00030,0.94707) (1.00041,0.93855) (1.00053,0.93011) (1.00068,0.92176) (1.00083,0.91349) (1.00101,0.90531) (1.00120,0.89722) (1.00141,0.88922) (1.00163,0.88130) (1.00188,0.87348) (1.00213,0.86574) (1.00241,0.85809) (1.00270,0.85053) (1.00301,0.84305) (1.00334,0.83567) (1.00368,0.82837) (1.00404,0.82117) (1.00441,0.81405) (1.00480,0.80702) (1.00521,0.80008) (1.00564,0.79322) (1.00608,0.78646) (1.00654,0.77978) (1.00701,0.77319) (1.00751,0.76669) (1.00801,0.76028) (1.00854,0.75395) (1.00908,0.74771) (1.00964,0.74156) (1.01022,0.73550) (1.01081,0.72952) (1.01142,0.72363) (1.01204,0.71782) (1.01268,0.71210) (1.01334,0.70647) (1.01402,0.70092) (1.01471,0.69546) (1.01542,0.69008) (1.01615,0.68478) (1.01689,0.67957) (1.01765,0.67445) (1.01842,0.66940) (1.01921,0.66445) (1.02002,0.65957) (1.02085,0.65478) (1.02169,0.65006) (1.02255,0.64543) (1.02343,0.64089) (1.02432,0.63642) (1.02523,0.63204) (1.02615,0.62773) (1.02709,0.62351) (1.02805,0.61937) (1.02903,0.61530) (1.03002,0.61132) (1.03103,0.60742) (1.03206,0.60359) (1.03310,0.59985) (1.03416,0.59618) (1.03523,0.59260) (1.03633,0.58909) (1.03744,0.58566) (1.03856,0.58230) (1.03970,0.57903) (1.04086,0.57583) (1.04204,0.57272) (1.04323,0.56967) (1.04444,0.56671) (1.04567,0.56383) (1.04691,0.56102) (1.04817,0.55829) (1.04944,0.55563) (1.05074,0.55306) (1.05205,0.55056) (1.05337,0.54814) (1.05472,0.54579) (1.05607,0.54353) (1.05745,0.54134) (1.05884,0.53923) (1.06025,0.53720) (1.06168,0.53524) (1.06312,0.53337) (1.06458,0.53157) (1.06606,0.52986) (1.06755,0.52822) (1.06906,0.52667) (1.07059,0.52519) (1.07213,0.52380) (1.07369,0.52249) (1.07526,0.52126) (1.07686,0.52012) (1.07847,0.51906) (1.08009,0.51808) (1.08174,0.51719) (1.08339,0.51639) (1.08507,0.51567) (1.08676,0.51505) (1.08847,0.51451) (1.09020,0.51407) (1.09194,0.51371) (1.09370,0.51346) (1.09548,0.51329) (1.09727,0.51323) (1.09908,0.51327) (1.10091,0.51340) (1.10275,0.51364) (1.10461,0.51399) (1.10649,0.51444) (1.10838,0.51500) (1.11029,0.51568) (1.11222,0.51647) (1.11416,0.51738) (1.11612,0.51842) (1.11810,0.51957) (1.12009,0.52086) (1.12210,0.52229) (1.12412,0.52385) (1.12617,0.52556) (1.12823,0.52741) (1.13030,0.52942) (1.13240,0.53159) (1.13451,0.53393) (1.13663,0.53644) (1.13878,0.53913) (1.14094,0.54201) (1.14311,0.54509) (1.14531,0.54838) (1.14752,0.55189) (1.14974,0.55564) (1.15199,0.55963) (1.15425,0.56388) (1.15652,0.56841) (1.15882,0.57324) (1.16113,0.57838) (1.16345,0.58387) (1.16580,0.58972) (1.16816,0.59597) (1.17053,0.60265) (1.17293,0.60980) (1.17534,0.61747) (1.17776,0.62571) (1.18021,0.63459) (1.18267,0.64417) (1.18514,0.65457) (1.18764,0.66589) (1.19015,0.67827) (1.19267,0.69191) (1.19522,0.70705) (1.19778,0.72403) (1.20036,0.74336) (1.20295,0.76577) (1.20556,0.79255) (1.20819,0.82617) (1.21083,0.87300) (1.21349,1.00000)} -- cycle;
\addplot[thick, black] coordinates {(1.00020,0.67482) (1.00050,0.64175) (1.00100,0.61252) (1.00200,0.57915) (1.00300,0.55759) (1.00400,0.54137) (1.00500,0.52828) (1.01000,0.48527) (1.01500,0.45912) (1.02000,0.44070) (1.02500,0.42686) (1.03000,0.41610) (1.03500,0.40759) (1.04000,0.40080) (1.04500,0.39540) (1.05000,0.39114) (1.05500,0.38787) (1.06000,0.38544) (1.06500,0.38377) (1.07000,0.38278) (1.07500,0.38241) (1.08000,0.38263) (1.08500,0.38339) (1.09000,0.38468) (1.09500,0.38648) (1.10000,0.38877) (1.10500,0.39156) (1.11000,0.39483) (1.11500,0.39860) (1.12000,0.40287) (1.12500,0.40766) (1.13000,0.41298) (1.13500,0.41887) (1.14000,0.42534) (1.14500,0.43243) (1.15000,0.44020) (1.15500,0.44868) (1.16000,0.45796) (1.16500,0.46810) (1.17000,0.47919) (1.17500,0.49136) (1.18000,0.50475) (1.18500,0.51953) (1.19000,0.53595) (1.19500,0.55429) (1.20000,0.57498) (1.20500,0.59859) (1.21000,0.62596) (1.21500,0.65845) (1.22000,0.69839) (1.22500,0.75070) (1.22700,0.77752) (1.22900,0.81020) (1.23100,0.85339) (1.23200,0.88293) (1.23300,0.92643) (1.23350,0.96895)};
\addplot[thick, black] coordinates {(1.00000,1.00000) (1.00001,0.99097) (1.00003,0.98202) (1.00008,0.97316) (1.00013,0.96438) (1.00021,0.95568) (1.00030,0.94707) (1.00041,0.93855) (1.00053,0.93011) (1.00068,0.92176) (1.00083,0.91349) (1.00101,0.90531) (1.00120,0.89722) (1.00141,0.88922) (1.00163,0.88130) (1.00188,0.87348) (1.00213,0.86574) (1.00241,0.85809) (1.00270,0.85053) (1.00301,0.84305) (1.00334,0.83567) (1.00368,0.82837) (1.00404,0.82117) (1.00441,0.81405) (1.00480,0.80702) (1.00521,0.80008) (1.00564,0.79322) (1.00608,0.78646) (1.00654,0.77978) (1.00701,0.77319) (1.00751,0.76669) (1.00801,0.76028) (1.00854,0.75395) (1.00908,0.74771) (1.00964,0.74156) (1.01022,0.73550) (1.01081,0.72952) (1.01142,0.72363) (1.01204,0.71782) (1.01268,0.71210) (1.01334,0.70647) (1.01402,0.70092) (1.01471,0.69546) (1.01542,0.69008) (1.01615,0.68478) (1.01689,0.67957) (1.01765,0.67445) (1.01842,0.66940) (1.01921,0.66445) (1.02002,0.65957) (1.02085,0.65478) (1.02169,0.65006) (1.02255,0.64543) (1.02343,0.64089) (1.02432,0.63642) (1.02523,0.63204) (1.02615,0.62773) (1.02709,0.62351) (1.02805,0.61937) (1.02903,0.61530) (1.03002,0.61132) (1.03103,0.60742) (1.03206,0.60359) (1.03310,0.59985) (1.03416,0.59618) (1.03523,0.59260) (1.03633,0.58909) (1.03744,0.58566) (1.03856,0.58230) (1.03970,0.57903) (1.04086,0.57583) (1.04204,0.57272) (1.04323,0.56967) (1.04444,0.56671) (1.04567,0.56383) (1.04691,0.56102) (1.04817,0.55829) (1.04944,0.55563) (1.05074,0.55306) (1.05205,0.55056) (1.05337,0.54814) (1.05472,0.54579) (1.05607,0.54353) (1.05745,0.54134) (1.05884,0.53923) (1.06025,0.53720) (1.06168,0.53524) (1.06312,0.53337) (1.06458,0.53157) (1.06606,0.52986) (1.06755,0.52822) (1.06906,0.52667) (1.07059,0.52519) (1.07213,0.52380) (1.07369,0.52249) (1.07526,0.52126) (1.07686,0.52012) (1.07847,0.51906) (1.08009,0.51808) (1.08174,0.51719) (1.08339,0.51639) (1.08507,0.51567) (1.08676,0.51505) (1.08847,0.51451) (1.09020,0.51407) (1.09194,0.51371) (1.09370,0.51346) (1.09548,0.51329) (1.09727,0.51323) (1.09908,0.51327) (1.10091,0.51340) (1.10275,0.51364) (1.10461,0.51399) (1.10649,0.51444) (1.10838,0.51500) (1.11029,0.51568) (1.11222,0.51647) (1.11416,0.51738) (1.11612,0.51842) (1.11810,0.51957) (1.12009,0.52086) (1.12210,0.52229) (1.12412,0.52385) (1.12617,0.52556) (1.12823,0.52741) (1.13030,0.52942) (1.13240,0.53159) (1.13451,0.53393) (1.13663,0.53644) (1.13878,0.53913) (1.14094,0.54201) (1.14311,0.54509) (1.14531,0.54838) (1.14752,0.55189) (1.14974,0.55564) (1.15199,0.55963) (1.15425,0.56388) (1.15652,0.56841) (1.15882,0.57324) (1.16113,0.57838) (1.16345,0.58387) (1.16580,0.58972) (1.16816,0.59597) (1.17053,0.60265) (1.17293,0.60980) (1.17534,0.61747) (1.17776,0.62571) (1.18021,0.63459) (1.18267,0.64417) (1.18514,0.65457) (1.18764,0.66589) (1.19015,0.67827) (1.19267,0.69191) (1.19522,0.70705) (1.19778,0.72403) (1.20036,0.74336) (1.20295,0.76577) (1.20556,0.79255) (1.20819,0.82617) (1.21083,0.87300) (1.21349,1.00000)};
\node at (axis cs:1.11,0.2) {sharp};
\node at (axis cs:1.11,0.78) {not sharp};
\node[align=center, font=\scriptsize] at (axis cs:1.268,0.5) {sharp\\ for\\ every\\ $\lambda$};
\node[fill=white, inner sep=1.5pt] at (axis cs:1.1,0.45) {?};
\end{axis}
\end{tikzpicture}

%% file: norm_correspondence.tex
\subsection{Circle and real-line norms}
Let $T_{\mathbb R}$ be the Fourier multiplier on $L^p(\mathbb R)$ with symbol
$m(\xi)=\alpha$ for $\xi>0$ and $m(\xi)=\beta$ for $\xi<0$.
The value at zero is immaterial on $\mathbb R$. On the circle, let $T_+$ and $T_-$ be the Fourier multipliers with symbol $m(n)$ for $n\ne0$
and with value $\alpha$, respectively $\beta$, at $n=0$, and let $T_0=(T_++T_-)/2$.
Thus $T_+=\alpha\Pp+\beta\Pm$, whereas $T_0=aI+bH_0$ for the conjugate-function operator $H_0$ (so $H_0 1=0$),
with $a=(\alpha+\beta)/2$ and $b=(\beta-\alpha)/(2i)$.

\begin{lemma}{Norm correspondence}{normcorrespondence}
For every $1<p<\infty$ and $\alpha,\beta\in\mathbb C$,
\[
\|T_+\|_{L^p(\mathbb T)}=\|T_-\|_{L^p(\mathbb T)}
=\|T_0\|_{L^p(\mathbb T)}=\|T_{\mathbb R}\|_{L^p(\mathbb R)}.
\]
\end{lemma}
\begin{proof}
Fix $0<\nu<1$, a trigonometric polynomial $F$ and a nonzero Schwartz function $g$ whose Fourier transform has compact support.
For all sufficiently small $h>0$, the Fourier supports of
$g(hx)e^{i\nu x}e^{inx}$ lie entirely in the positive half-line for $n\ge0$ and in the negative half-line for $n<0$.
Consequently the multiplier acts exactly as
\[
T_{\mathbb R}\bigl(g(hx)e^{i\nu x}F(x)\bigr)
=g(hx)e^{i\nu x}(T_+F)(x).
\]
For any continuous $2\pi$-periodic $A$, averaging over periods gives
\[
\lim_{h\downarrow0}h\int_{\mathbb R}|g(hx)|^p A(x)\,dx
=\left(\int_{\mathbb R}|g(x)|^p\,dx\right)
\left(\int_{\mathbb T}A(t)\,\frac{dt}{2\pi}\right).
\]
Apply this identity to $A=|T_+F|^p$ and $A=|F|^p$. It follows that $\|T_+\|\le\|T_{\mathbb R}\|$.
Using $e^{-i\nu x}$ instead proves $\|T_-\|\le\|T_{\mathbb R}\|$; since $T_0=(T_++T_-)/2$, the triangle inequality gives the same bound for $T_0$.

Conversely, take a Schwartz function $f$ with $\widehat f\in C_c^\infty(\mathbb R\setminus\{0\})$ and set
\[
F_N(t)=\sum_{k\in\mathbb Z}f\bigl(N(t+2\pi k)\bigr).
\]
Its $n$th Fourier coefficient is $(2\pi N)^{-1}\widehat f(n/N)$, where $\widehat f(\xi)=\int f(x)e^{-ix\xi}\,dx$.
Only finitely many coefficients are nonzero, and the constant coefficient vanishes.
Because $m(n/N)=m(n)$ for $n\ne0$, applying any of $T_+,T_-,T_0$ to $F_N$ gives $\sum_{k\in\mathbb Z}(T_{\mathbb R}f)\bigl(N(t+2\pi k)\bigr)$, the corresponding periodization of $T_{\mathbb R}f$.
Both $f$ and $T_{\mathbb R}f$ are Schwartz. Their rapidly decreasing tails therefore give
\[
\lim_{N\to\infty}2\pi N\|F_N\|_{L^p(\mathbb T)}^p=\|f\|_{L^p(\mathbb R)}^p,
\qquad
\lim_{N\to\infty}2\pi N\|T_jF_N\|_{L^p(\mathbb T)}^p=\|T_{\mathbb R}f\|_{L^p(\mathbb R)}^p
\]
for $j\in\{+,-,0\}$. Hence $\|T_{\mathbb R}f\|_p\le\|T_j\|\|f\|_p$.
Such $f$ are dense in $L^p(\mathbb R)$ for $1<p<\infty$ (cut off the Fourier transform smoothly, first at infinity and then near zero), which proves the reverse inequalities.
\end{proof}
In particular, the classical norms in \cite{HKV,HV,Pich} apply to the projection convention used here.

%% file: sec2_obstacle.tex
\subsection{\texorpdfstring{The function $\GK_p$}{The function GKp}}\label{subsec:GK}
The matrix that defines $\GK_p(\alpha,\beta)$ in the introduction gives $\GK_p(\alpha,\beta)=|\alpha|\GK_p(\beta/\alpha)$ when $\alpha\ne0$,
$\GK_p(0,\beta)=|\beta|/\sin(\pi/p)$, and $\GK_2(\alpha,\beta)=\max(|\alpha|,|\beta|)$.
The squared Frobenius norm and the squared modulus of the determinant of this matrix are
$|\alpha|^2+|\beta|^2+|\beta-\alpha|^2\cot^2(\pi/p)$ and $|\alpha\beta|^2$.
They determine its singular values and are unchanged by interchanging $\alpha$ and $\beta$, conjugating both coefficients or replacing $p$ by $p'$.
Together with homogeneity, this gives
\[
\GK_p(\bar\rho)=\GK_p(\rho),\qquad
\GK_p(\rho)=|\rho|\GK_p(1/\rho)\ (\rho\ne0),\qquad
\GK_p(\rho)=\GK_{p'}(\rho).
\]
In the normalized case, $\GK_p(\rho)^2$ is the larger root of
\begin{equation}\label{eq:GK}
X^2 - \bigl(1 + |\rho|^2 + |1-\rho|^2 \cot^2\theta_0\bigr) X + |\rho|^2 = 0 ,
\end{equation}
that is, the square of the larger singular value of the matrix $\bigl(\begin{smallmatrix} 1 & (\rho - 1)\cot\theta_0 \\ 0 & \rho \end{smallmatrix}\bigr)$.
In particular $\GK_p(0) = 1/\sin(\pi/p)$
and, for $1 < p < 2$, $\GK_p(-1) = \tan(\pi/(2p))$: the norms of $\Pp$ \cite{HV} and of $H$ \cite{Pich}. Pichorides works with real-valued functions, but for real $a,b$ the real and complex norms of $aI+bH$ coincide \cite[p.~251]{HKV}. For $\rho = \lambda\in[-1,1)$ and
$1 < p < 2$, \eqref{eq:GK} is equivalent to
\begin{equation}\label{eq:GKreal}
(1 - \lambda)\, C = s_0 \,(C^2 - \lambda), \qquad C = \GK_p(\lambda), \quad s_0 = \sin\theta_0 ,
\end{equation}
as one checks by squaring; $C$ is the larger root of this quadratic, namely $C=\bigl((1-\lambda)+\sqrt{(1-\lambda)^2+4\lambda s_0^2}\bigr)/(2s_0)$.

\subsection{Reduction to an obstacle problem}\label{subsec:obstacle}
For a trigonometric polynomial $f$ put $z = \Pp f$ and $w = \overline{\Pm f}$: both are analytic polynomials, $w(0) = 0$, $f = z + \bar w$ on
$\T$, and every such pair arises. Hence, by density, $N_p(\rho) \le C$ if and only if
\begin{equation}\label{eq:pairs}
\int_\T G_C(z, w)\, \frac{d\theta}{2\pi} \ge 0, \qquad G_C(z, w) := C^p |z + \bar w|^p - |z + \rho\bar w|^p ,
\end{equation}
for all polynomials $z, w$ with $w(0) = 0$. Where $zw \ne 0$ put $y = \log(|z|/|w|)$ and $t = \arg(zw)$. Since
$|z + \bar w|^2 = |zw|\,(2\cosh y + 2\cos t)$ and $|z + \rho \bar w|^2 = |zw|\,(e^y + |\rho|^2 e^{-y} + 2\operatorname{Re}(\bar\rho e^{it}))$,
\[
G_C(z, w) = |zw|^q\, \Gamma_C(y, t), \qquad
\Gamma_C(y, t) := C^p (2\cosh y + 2\cos t)^q - \bigl(e^y + |\rho|^2 e^{-y} + 2 \operatorname{Re}(\bar\rho e^{it})\bigr)^q .
\]
The \emph{obstacle} is $m_C(t) := \inf_{y \in \mathbb{R}} \Gamma_C(y, t)$. Testing \eqref{eq:pairs} with $z\equiv1$, $w\equiv0$ shows that $N_p(\rho)\ge1$, and testing it with $z\equiv0$,
$w(\zeta)=\zeta$ shows that $N_p(\rho)\ge|\rho|$. From now on we assume that $C > \max(1, |\rho|)$. Then $\Gamma_C(y, t) \ge (C^p - 1 + o(1)) e^{qy}$ as $y \to +\infty$ and
$\Gamma_C(y,t) \ge (C^p - |\rho|^p + o(1)) e^{-qy}$ as $y \to -\infty$, uniformly in $t$; so the infimum is attained in a fixed interval
$[-Y_0, Y_0]$, and $m_C$ is finite and continuous. If $\rho$ is real, $m_C$ is even. In terms of $\zeta = e^{y + it}$ and $G(\zeta) = G_C(\zeta, 1) = C^p |\zeta + 1|^p - |\zeta + \rho|^p$ we have
$\Gamma_C(y, t) = |\zeta|^{-q}\, G(\zeta)$, so $m_C(t) = \inf_{r > 0} r^{-q} G(r e^{it})$.

\begin{definition}{}{qsub}
A $2\pi$-periodic $\varphi : \mathbb{R} \to [-\infty, \infty)$ is \emph{$q$-subtrigonometric} if it is finite and
$\zeta \mapsto |\zeta|^q \varphi(\arg\zeta)$ is subharmonic on $\mathbb{C} \setminus \{0\}$.
\end{definition}
In polar coordinates $\Delta(r^q \varphi(\theta)) = r^{q-2}(\varphi'' + q^2\varphi)$, so $\varphi$ is $q$-subtrigonometric if and only if $\varphi$
is continuous and $\varphi'' + q^2 \varphi \ge 0$ in the sense of distributions on $\mathbb{R}$ (``trigonometrically $q$-convex'' functions,
\cite[Lecture~8]{Levin}). Equivalently, by \cite[Proposition~3.3]{HKV} applied locally with $q$ in place of $p$, $x\mapsto\varphi(x/q)$ is trigonometrically convex with frequency one in the sense of \cite[(3.1)]{HKV}; indeed $f(x)=\varphi(x/q)$ satisfies $f''+f=q^{-2}(\varphi''+q^2\varphi)(x/q)$. We apply the results of \cite[Section~3]{HKV} to $\varphi$ through this rescaling.

\begin{theorem}{Obstacle characterization}{R}
Let $1 < p < \infty$, $\rho \in \mathbb{C}$ and $C > \max(1, |\rho|)$. Then $N_p(\rho) \le C$ if and only if there is a $q$-subtrigonometric
$\varphi$ with $\varphi \le m_C$ on $\mathbb{R}$. Hence $N_p(\rho) = \inf\{C : \text{such a } \varphi \text{ exists}\}$.
\end{theorem}
\begin{proof}
\emph{``If''.} The function $S(\zeta) = |\zeta|^q \varphi(\arg\zeta)$ is subharmonic on $\mathbb{C} \setminus \{0\}$ and tends to $0$ at $0$ ($\varphi$ is
bounded), so it extends subharmonically to $\mathbb{C}$ with $S(0) = 0$. Then, as in \cite[Remark~2.3]{HV}, $\Psi(z, w) = S(zw)$ is plurisubharmonic and
$\Psi \le G_C$: where $zw \ne 0$, $\Psi = |zw|^q \varphi(t) \le |zw|^q m_C(t) \le G_C$; where $zw = 0$, $\Psi = 0 \le G_C$, since
$G_C(z, 0) = (C^p - 1)|z|^p$ and $G_C(0, w) = (C^p - |\rho|^p)|w|^p$. For polynomials with $w(0) = 0$ the sub-mean-value property of
the subharmonic function $\zeta\mapsto\Psi(z(\zeta), w(\zeta))$ on the disc gives $\int_\T G_C(z, w)\,d\theta/(2\pi) \ge \int_\T \Psi(z, w)\,d\theta/(2\pi) \ge \Psi(z(0), 0) = 0$; apply \eqref{eq:pairs}.

\emph{``Only if''.} Let $g$ be a polynomial with $g(0) = 0$, $g \not\equiv 0$, and write $g = \zeta^k B h$ with $k \ge 1$, $B$ a
finite Blaschke product and $h$ zero-free in the open disc. For a real trigonometric polynomial $y(\theta)$ let $Y$ be the polynomial
with $\operatorname{Re} Y = y$ on $\T$ and $\operatorname{Im} Y(0) = 0$, and put $z = B h^{1/2} e^{Y/2}$, $w = \zeta^k h^{1/2} e^{-Y/2}$.
Note that $h$ is a polynomial. Write $h=h_0\prod_j(\zeta-e^{i\gamma_j})$ with $h_0$ zero-free on the closed disc; then $h_0^{1/2}$ is holomorphic near the closed disc, and each $(\zeta-e^{i\gamma_j})^{1/2}$ has a branch in the disc algebra, since $\zeta-e^{i\gamma_j}$ takes values in a closed half-plane with $0$ on its boundary. Thus $h^{1/2}=h_0^{1/2}\prod_j(\zeta-e^{i\gamma_j})^{1/2}$ is in the disc algebra, and hence so are $z$ and $w$; moreover $w(0) = 0$, $zw = g$, and $|z|^2 = |g| e^y$, $|w|^2 = |g| e^{-y}$ on $\T$. Since $f = z + \bar w$ is
continuous with $\Pp f = z$, $\Pm f = \bar w$, the bound $N_p(\rho) \le C$ gives
\begin{equation}\label{eq:lift}
\int_\T |g|^q\, \Gamma_C\bigl(y(\theta), \arg g(\theta)\bigr) \frac{d\theta}{2\pi} \ge 0 \qquad \text{for every real trigonometric polynomial } y .
\end{equation}
To choose $y$, fix $\varepsilon > 0$. For each $t$ choose $y_t \in [-Y_0, Y_0]$ with $\Gamma_C(y_t, t) < m_C(t) + \varepsilon$; since
$\Gamma_C(y_t, \cdot)$ and $m_C$ are continuous, this persists on an open arc around $t$, so there is a step function $\tilde y$ with values in $[-Y_0, Y_0]$ and
$\Gamma_C(\tilde y(t), t) < m_C(t) + \varepsilon$ for all $t$. Let $u = \tilde y(\arg g)$, a bounded measurable function on $\T$. The Fej\'er means of $u$
are real trigonometric polynomials bounded by $Y_0$ that converge to $u$ almost everywhere; dominated convergence in \eqref{eq:lift} gives
$\int_\T |g|^q (m_C(\arg g) + \varepsilon)\,d\theta/(2\pi) \ge 0$. Since $\varepsilon>0$ is arbitrary, $\int_\T M(g)\, d\theta/(2\pi) \ge 0$ for every polynomial $g$ with $g(0) = 0$, where
$M(\zeta) = |\zeta|^q m_C(\arg\zeta)$, $M(0) = 0$, is continuous on $\mathbb{C}$.

Now apply Cole's theorem (see~\cite{Gamelin}) in the form \cite[Theorem~2.1]{HKV} (the case $E=\{0\}$ there): a continuous $M$ with $\int_{\T}M(g)\,d\theta/(2\pi)\ge0$ for every analytic polynomial $g$ satisfying $g(0)=0$ has a subharmonic minorant nonnegative at $0$. Our $M$ satisfies these hypotheses, so it has such a minorant. Take the upper-semicontinuous regularization of the supremum of all subharmonic minorants of $M$. The family is locally bounded above by the continuous function $M$, so this regularization is subharmonic and still lies below $M$; it is therefore the largest minorant, denoted $\underline{M}$. Then $\underline{M} \le M$ and $\underline{M}(0) \ge 0$. For
$\tau > 0$, $\zeta \mapsto \tau^{-q} \underline{M}(\tau\zeta)$ is a subharmonic minorant of $\tau^{-q} M(\tau\zeta) = M(\zeta)$; so it is $\le \underline{M}$, and
by symmetry $\underline{M}(\tau\zeta) = \tau^q \underline{M}(\zeta)$. Hence $\underline{M}(\zeta) = |\zeta|^q \varphi(\arg\zeta)$ with $\varphi(t) = \underline{M}(e^{it}) \le m_C(t)$.
If $\varphi(t_0) = -\infty$, then $\underline{M} = -\infty$ on a ray; this is impossible, since a ray is not polar and $\underline{M} \not\equiv -\infty$. Thus $\varphi$ is finite and its homogeneous extension is the subharmonic function $\underline{M}$; by Definition~\ref{def:qsub}, $\varphi$ is
$q$-subtrigonometric.
\end{proof}

\subsection{An angular chord inequality}
\begin{lemma}{Chord inequality}{chord}
Let $\varphi$ be $q$-subtrigonometric, $c \in \mathbb{R}$ and $0 < s \le \pi/q$. Then
$\varphi(c - s) + \varphi(c + s) \ge 2 \cos(qs)\, \varphi(c)$.
\end{lemma}
\begin{proof}
Let $\nu(t) = \sin\bigl(q(s - |t - c|)\bigr)$ for $|t - c| \le s$ and $\nu = 0$ otherwise. Then $\nu \ge 0$ (as $qs \le \pi$), $\nu$ is Lipschitz
with compact support, and $\nu' $ jumps by $q$ at $c \pm s$ and by $-2q\cos(qs)$ at $c$, so
$\nu'' + q^2 \nu = q\,(\delta_{c-s} + \delta_{c+s}) - 2q \cos(qs)\, \delta_c$. Pairing the positive distribution $\varphi'' + q^2\varphi$ with
$\nu$ (approximate $\nu$ by smooth functions; $\varphi$ is continuous) gives
$0 \le q\,[\varphi(c-s) + \varphi(c+s) - 2\cos(qs)\varphi(c)]$.
\end{proof}
\noindent Sections~3 and~4 use only the case $s=\pi/(2q)$, the arch inequality of \cite[Proposition~3.4(1)]{HKV}; for $s>\pi/(2q)$ the lemma gives, through Theorem~\ref{thm:R}, further necessary conditions for $N_p(\rho)\le C$.

%% file: sec3_nonreal.tex
In this section $1<p<\infty$, $p\ne2$ and $\rho\in\mathbb C$; $G$ and $m_C$ are as in Section~\ref{subsec:obstacle}, and $\GK=\GK_p(\rho)$ is given by \eqref{eq:GK}. We show that for non-real $\rho$ the obstacle at $C=\GK$ violates the arch inequality; this gives Theorem~\ref{thm:classification}(a).
If $\rho \ne 1$, then $\GK > \max(1, |\rho|)$: the left side of the quadratic in \eqref{eq:GK} equals $(X - 1)(X - |\rho|^2) - |1-\rho|^2 \cot^2\theta_0 \, X$, which is
negative at $X = \max(1, |\rho|^2)$.

A $2\pi$-periodic $q$-subtrigonometric function $\varphi$ satisfies the \emph{arch inequality} $\varphi(t) + \varphi(t + \pi/q) \ge 0$
for all $t$ \cite[Proposition~3.4(1)]{HKV} (it is also Lemma~\ref{lem:chord} with $s = \pi/(2q)$), and $\pi/q = 2\pi/p$. With Theorem~\ref{thm:R} this gives the \emph{arch test}: for every $C > \max(1, |\rho|)$,
\[ m_C(t_1) + m_C(t_1 + 2\pi/p) < 0 \ \text{ for some } t_1 \quad \Longrightarrow \quad \|\Pp + \rho \Pm\|_p > C . \tag{3.1}\label{eq:arch} \]

\subsection{The angular window}
Let $C > \max(1, |\rho|)$ and $\rho \ne 1$. Expanding $|\rho + \zeta|^2 - C^2 |1 + \zeta|^2 > 0$ shows that
\[ U_C := \{\zeta : G(\zeta) < 0\} = \{\zeta : |\zeta + \rho| > C |\zeta + 1|\} \]
is the open disc with center $c = -(C^2 - \rho)/(C^2 - 1)$ and radius $R$, $R^2 = |c|^2 - (C^2 - |\rho|^2)/(C^2 - 1)$. It contains $-1$ and
does not contain $0$ (since $|\rho| < C$). Because $G(r e^{it})/r^q \to +\infty$ as $r \to 0$ and as $r \to \infty$, we have $m_C(t) < 0$
exactly when the ray $\arg \zeta = t$ meets $U_C$, and $m_C(t) = 0$ when the ray is tangent to $\partial U_C$ (the infimum is then attained at
the tangent point). So $\{t : m_C(t) < 0\}$ is the open \emph{window} $(\arg c - \psi, \arg c + \psi)$, where $\psi = \psi(C) \in (0, \pi/2)$ is
half the angle that $U_C$ subtends at $0$: $\sin\psi = R/|c|$, that is,
\[ \cos^2 \psi(C) = \frac{(C^2 - |\rho|^2)(C^2 - 1)}{|C^2 - \rho|^2} . \tag{3.2}\label{eq:window} \]

\begin{lemma}{Window width at the Gohberg--Krupnik value}{W}
Let $\rho \ne 1$. Then $C = \GK_p(\rho)$ is the unique $C > \max(1, |\rho|)$ at which the window has width $2\psi(C) = 2\pi/\max(p, p')$.
\end{lemma}
\begin{proof}
Since $\psi \in (0, \pi/2)$ and $\pi/\max(p, p') \in (0, \pi/2)$, the condition is $\cos^2\psi = \cos^2\theta_0$ (note
$\cos^2(\pi/p) = \cos^2(\pi/p')$). With $X = C^2$, \eqref{eq:window} turns it into $(X - |\rho|^2)(X - 1) = \cos^2\theta_0 \, (X^2 - 2X \operatorname{Re}\rho + |\rho|^2)$,
that is, after division by $\sin^2\theta_0$,
\[ X^2 - \frac{1 + |\rho|^2 - 2 \cos^2\theta_0 \operatorname{Re}\rho}{\sin^2\theta_0}\, X + |\rho|^2 = 0 . \]
Since $(1 + |\rho|^2)/\sin^2\theta_0 = (1 + |\rho|^2)(1 + \cot^2\theta_0)$, the middle coefficient is $1 + |\rho|^2 + |1 - \rho|^2\cot^2\theta_0$:
this is the quadratic of \eqref{eq:GK}. Its roots have product $|\rho|^2$, so the smaller root is $|\rho|^2/\GK^2 < 1$ and is excluded by $C > 1$.
\end{proof}

\subsection{Non-real ratios}
\begin{theorem}{Strict inequality off the real line}{A}
Let $p \ne 2$ and $\rho \in \mathbb{C} \setminus \mathbb{R}$. Then $\|\Pp + \rho \Pm\|_p > \GK_p(\rho)$.
\end{theorem}
\begin{proof}
Put $C = \GK_p(\rho)$; $C > \max(1, |\rho|)$ since $\rho \ne 1$.

The two tangent lines from $0$ to $\partial U_C$ touch it at $\zeta_1, \zeta_2$; their arguments are zeros of $m_C$ that are $2\pi/p$ apart. Indeed, these points
have the same modulus $r = (|c|^2 - R^2)^{1/2}$ and the arguments $\arg c \mp \psi$. By Lemma~\ref{lem:W} the angular gap is $2\pi/\max(p, p')$. If $p > 2$
it is $2\pi/p$. If $p < 2$ it is $2\pi/p' = 2\pi - 2\pi/p$. After a relabeling, in both cases $t_2 \equiv t_1 + 2\pi/p \pmod{2\pi}$, where
$t_k = \arg \zeta_k$. By the window description, $m_C(t_1) = m_C(t_2) = 0$, attained at radius $r$.

At the fixed radius $r$ put $\mu(t) := G(r e^{it})/r^q$. Then $m_C \le \mu$ and $\mu(t_1) = \mu(t_2) = 0$, so
\[ M(t) := m_C(t) + m_C(t + 2\pi/p) \ \le\ \widetilde M(t) := \mu(t) + \mu(t + 2\pi/p), \qquad \widetilde M(t_1) = 0 . \]

To compute the first-order term of $\widetilde M$ at $t_1$, write $w = (\zeta + \rho)/(\zeta + 1)$ and $L = \log C - \log |w|$. Then
$G = |\rho + \zeta|^p (e^{pL} - 1)$, and $L(\zeta_k) = 0$. So at $\zeta_k$,
$(d/dt)\,G(r e^{it}) = p\, |\rho + \zeta_k|^p \, dL/dt$ and $dL/dt = -\operatorname{Re}\big(i\zeta\, w'/w\big)$, with
$w'/w = (1 - \rho)/\big((\zeta + \rho)(\zeta + 1)\big)$. The ray through $\zeta_k$ is tangent to the level circle $|w| = C$ at $\zeta_k$, so
$\operatorname{Re}(\zeta_k w'/w) = 0$, and therefore $|\operatorname{Re}(i\zeta_k w'/w)| = |\zeta_k w'/w|$. With $|\zeta_k + \rho| = C |\zeta_k + 1|$:
\[ |\mu'(t_k)| = p\, |1 - \rho|\, r^{1-q}\, C^{p-1}\, |\zeta_k + 1|^{p-2} > 0 . \]
The signs of $\mu'(t_1)$ and $\mu'(t_2)$ are opposite. The circle $|\zeta| = r$ meets $\partial U_C$ orthogonally at $\zeta_1$ and $\zeta_2$, and its arc between them lies in
$U_C$. So, as $t$ increases, $\mu$ changes from positive to negative at one end of the window and from negative to positive at the other. Hence
\[ \widetilde M'(t_1) = \pm\, p\, |1 - \rho|\, r^{1-q}\, C^{p-1} \big( |\zeta_1 + 1|^{p-2} - |\zeta_2 + 1|^{p-2} \big) . \]

This first-order term vanishes only for real $\rho$. Since $p \ne 2$, $\widetilde M'(t_1) = 0$ if and only if $|\zeta_1 + 1| = |\zeta_2 + 1|$, that is,
if and only if $-1$ lies on the perpendicular bisector of the chord $\zeta_1\zeta_2$. Both $0$ and $c$ are equidistant from $\zeta_1$ and $\zeta_2$, so this
bisector is the line through $0$ and $c$, and the condition becomes $c \in \mathbb{R}$, that is, $C^2 - \rho \in \mathbb{R}$, or equivalently $\rho \in \mathbb{R}$.

Hence, for $\rho \notin \mathbb{R}$, we get $\widetilde M'(t_1) \ne 0$ and $\widetilde M(t_1) = 0$. So $M(t) \le \widetilde M(t) < 0$ for
some $t$ near $t_1$, and \eqref{eq:arch} gives $\|\Pp + \rho\Pm\|_p > C$.
\end{proof}

\begin{remark}[Remark (real ratios)]
For real $\rho = \lambda$ the configuration is symmetric about the real axis and $\widetilde M'(t_1) = 0$, so the arch test must be decided at second
order. Theorem~\ref{thm:L} does this when $\lambda>\lambda_{\mathrm{loc}}(p)$; unlike the first-order bound above, it needs a nondegenerate minimum in the radial variable.
\end{remark}

%% file: sec4a_criterion.tex
\subsection{\texorpdfstring{Contact at $\pm\pi/p$ and the constant $K$}{Contact at +-pi/p and the constant K}}\label{subsec:contact}
For $C>1$ the function $G$ of Section~\ref{subsec:obstacle} is negative exactly on the open disc
$U_C = \{|\zeta + \lambda| > C|\zeta + 1|\} = \{|\zeta + \kappa| < R\}$ with $\kappa = (C^2 - \lambda)/(C^2 - 1) > 0$ and
$\kappa^2 - R^2 = (C^2 - \lambda^2)/(C^2 - 1) > 0$, so that $R = C(1-\lambda)/(C^2-1)$ and $0 \notin \overline{U_C}$.

We abbreviate $\GK=\GK_p(\lambda)$ and write $m_{\GK}$ for $m_C$ with $C=\GK$.

\begin{lemma}{Contact at the Gohberg--Krupnik value}{E}
Let $\lambda \in [-1, 1)$ and $C > 1$. Then $m_C(\pm\theta_0) \ge 0$ if and only if $C \ge \GK_p(\lambda)$. At $C = \GK_p(\lambda)$ one has
$m_C(\pm\theta_0) = 0$, attained only at $\zeta_* = r_* e^{\pm i\theta_0}$, $r_* = \kappa c_0$, where $|\zeta_* + \lambda| = C|\zeta_* + 1|$.
\end{lemma}
\begin{proof}
On the ray $\arg\zeta = \theta_0$ we have $r^{-q} G \to +\infty$ as $r \to 0$ or $r \to \infty$; so $m_C(\theta_0) < 0$ if and only if the ray meets $U_C$,
and $m_C(\theta_0) = 0$ if and only if it touches $\overline{U_C}$ without meeting $U_C$. Since $\cos\theta_0 < 0$, the ray meets $U_C$ if and only if the distance
$\kappa \sin\theta_0$ from the center $-\kappa$ to the line is less than $R$. Tangency, $\kappa^2 \sin^2\theta_0 = R^2$, reads
$(C^2 - \lambda)^2 \cos^2\theta_0 = (C^2 - \lambda^2)(C^2 - 1)$, which with $X = C^2$ is \eqref{eq:GK}; its smaller root is
$\lambda^2/\GK^2 < 1$. So $\kappa^2\sin^2\theta_0 - R^2 = (C^2 - \lambda^2)/(C^2 - 1) - \kappa^2\cos^2\theta_0$, a continuous function of
$C > 1$, vanishes only at $C = \GK$; it tends to $-\infty$ as $C \downarrow 1$ (where $\kappa \to \infty$) and to $\sin^2\theta_0 > 0$ as
$C \to \infty$. Hence the ray meets $U_C$ for $1 < C < \GK$ and misses $\overline{U_C}$ for $C > \GK$. (The foot of the perpendicular,
$-\kappa\cos\theta_0\, e^{i\theta_0}$, lies on the ray, and $0 \notin U_C$.) At tangency the contact point is the foot of the perpendicular, $\operatorname{Re}\zeta_* = -r_*^2/\kappa$, so
$\cos\theta_0 = -r_*/\kappa$. The case $-\theta_0$ is the mirror image.
\end{proof}

For every $\lambda\in[-1,1)$ we define $K$ by the closed form \eqref{eq:K} below, with $C=\GK_p(\lambda)$; for $0<\lambda<1$ this is the constant of the introduction. It is determined by the slope of the obstacle at the contact angle: with $y_*=\log r_*$ we show that $K=-q^{-1}\partial_t\Gamma_C(y_*,\theta_0)=-m_C'(\theta_0)/q$.
Uniqueness of the minimizing $y_*$ (Lemma~\ref{lem:E}) and locally uniform coercivity (Section~\ref{subsec:obstacle}) imply that minimizers $y_t$ of $\Gamma_C(\cdot,t)$ tend to $y_*$ as $t\to\theta_0$. Minimality gives \[ \Gamma_C(y_t,t)-\Gamma_C(y_t,\theta_0)\le m_C(t)-m_C(\theta_0)\le\Gamma_C(y_*,t)-\Gamma_C(y_*,\theta_0). \] Dividing by $t-\theta_0$ (reversing inequalities for negative increments) and using continuity of $\partial_t\Gamma_C$ gives $m_C'(\theta_0)=\partial_t\Gamma_C(y_*,\theta_0)$. It remains to show that $-q^{-1}\partial_t\Gamma_C(y_*,\theta_0)$ is given by the closed form
\begin{equation}\label{eq:K}
K = 2 (1 - \lambda)\, C\, s_0^{p-2} c_0^{1-q} (C^2 + \lambda)^{q-1}
  = \frac{2 (1-\lambda)^p C^p (C^2 + \lambda)^{q-1}}{s_0\, c_0^{q-1} (C^2 - \lambda)^{p-1}} .
\end{equation}
Indeed, $\partial_t \Gamma_C = -2q \sin t\,[C^p (2\cosh y + 2\cos t)^{q-1} - \lambda (e^y + \lambda^2 e^{-y} + 2\lambda\cos t)^{q-1}]$, and at
$\zeta_*$ the two bases are $|\zeta_* + 1|^2/r_*$ and $|\zeta_* + \lambda|^2/r_* = C^2 |\zeta_* + 1|^2/r_*$, so
$-q^{-1}\partial_t\Gamma_C(y_*,\theta_0) = 2 s_0\, r_*^{1-q} C^{p-2} (C^2 - \lambda)\, |\zeta_* + 1|^{p-2}$. With $r_* = c_0 (C^2 - \lambda)/(C^2 - 1)$ and
\[ |\zeta_* + 1|^2 = r_*^2 - 2 r_*^2/\kappa + 1 = 1+\kappa c_0^2(\kappa-2) = \frac{(1 - \lambda)^2 (C^2 + \lambda)}{(C^2 - 1)(C^2 - \lambda)} , \]
by $\kappa^2c_0^2=\kappa^2-R^2=(C^2-\lambda^2)/(C^2-1)$ (tangency, proof of Lemma~\ref{lem:E}),
this is
\[ 2 s_0 c_0^{1-q} (1 - \lambda)^{p-2} C^{p-2} (C^2 + \lambda)^{q-1} (C^2 - \lambda)^{3-p} , \]
and \eqref{eq:GKreal} turns it into both forms of \eqref{eq:K}.
For $\lambda = 0$, $K = 2 c_0^{1-q}/s_0$, the constant $b_p$ of the Hollenbeck--Verbitsky inequality \cite[(1.12)--(1.13)]{HV}.

\subsection{The one-variable criterion and strict inequality for ratios near 1}\label{subsec:criterion}

\begin{proposition}{One-variable criterion}{Q}
Let $1<p<2$ and $\lambda\in[-1,1)$, and put $C=\GK_p(\lambda)$. Then $\|\Pp + \lambda \Pm\|_p = C$ if and only if $m_{\GK}(t) \ge K \cos(q|t|)$ for all $|t| \le \pi$, and if and only if
\[ \mathcal{D}_C(z) := C^p |1 + z|^p - |1 + \lambda z|^p - K \operatorname{Re} z^q \ \ge\ 0 \qquad (z \in \mathbb{C}). \tag{$*$} \]
\end{proposition}
\begin{proof}
The second equivalence is the definition of $m_C$ after $z \mapsto 1/z$: for $\zeta=1/z$ one has $|\zeta|^p\mathcal{D}_C(1/\zeta)=C^p|\zeta+1|^p-|\zeta+\lambda|^p-K|\zeta|^q\cos(q\arg\zeta)$, so $(*)$ holds if and only if
$r^{-q}\bigl(C^p|1+re^{it}|^p-|\lambda+re^{it}|^p\bigr)\ge K\cos(qt)$ for all $r>0$ and $|t|\le\pi$.
\emph{``If''.} The $2\pi$-periodic extension of $t \mapsto K\cos(q|t|)$, $|t|\le\pi$, is $q$-subtrigonometric: it solves $\varphi'' + q^2 \varphi = 0$ except at the odd multiples of $\pi$, and
there its derivative jumps from $-Kq \sin(q\pi)$ to $+Kq\sin(q\pi)$, an upward jump. It lies below $m_{\GK}$, so Theorem~\ref{thm:R} gives
$\|\Pp + \lambda\Pm\|_p \le \GK$; the reverse inequality is the Gohberg--Krupnik bound.
\emph{``Only if''.} By Theorem~\ref{thm:R} there is a $2\pi$-periodic $q$-subtrigonometric $\varphi \le m_{\GK}$. Since $m_{\GK}(\pm\theta_0) = 0$ (Lemma~\ref{lem:E})
and $\varphi(-\theta_0) + \varphi(\theta_0) \ge 0$ by Lemma~\ref{lem:chord} with $s=\pi/(2q)$,
we have $\varphi(\pm\theta_0) = 0$. Hence, on the arch $[-\theta_0, \theta_0]$ of length $\pi/q$, $\varphi(t)=A_{\varphi}\cos(qt)+B_{\varphi}\sin(qt)$ for some constants $A_{\varphi},B_{\varphi}$ \cite[Proposition~3.4(2)]{HKV}; since $\varphi(\theta_0)=0$ and $q\theta_0=\pi/2$, we get $B_{\varphi}=0$, so $\varphi = A_{\varphi}\cos(qt)$.
By Section~\ref{subsec:contact}, $m_{\GK}$ is differentiable at $\theta_0$ with $m'_{\GK}(\theta_0)=-Kq$. Since $m_{\GK} - \varphi \ge 0$ with equality at
$\theta_0$, comparing left derivatives gives $m_{\GK}'(\theta_0) + A_{\varphi}q \le 0$, so $A_{\varphi} \le K$. On the right, \cite[Lemma~3.1]{HKV} gives $\varphi'(\theta_0^+) \ge \varphi'(\theta_0^-)$, and $\varphi'(\theta_0^-) = -A_{\varphi}q$, so $\varphi'(\theta_0^+) \ge -A_{\varphi}q$; and
tangency gives $\varphi'(\theta_0^+) \le m_{\GK}'(\theta_0) = -Kq$; hence $A_{\varphi} = K$ and $\varphi'(\theta_0^+) = -Kq$. A $q$-subtrigonometric
function lies, on any interval of length at most $\pi/q$, above the sinusoid with its value and right derivative at the left end \cite[Lemma~3.2]{HKV}; at
$\theta_0$ this sinusoid is $K\cos(qt)$, since $\varphi(\theta_0)=0$ and $\varphi'(\theta_0^+)=-Kq$, and $[\theta_0, \pi]$ has length $\pi - \pi/p < \pi/q$. So $m_{\GK} \ge \varphi \ge K\cos(qt)$ on $[\theta_0, \pi]$,
on the arch $m_{\GK} \ge \varphi = K \cos(qt)$, and the rest follows by evenness.
\end{proof}

\begin{proposition}{Strict inequality near $\lambda = 1$}{F}
Let $1<p<2$, and let $A$, $s_*$ and $\Omega$ be as defined before Theorem~\ref{thm:classification}. If $\Omega(p) < 0$, then $\|\Pp + \lambda\Pm\|_p > \GK_p(\lambda)$ for all $\lambda < 1$ sufficiently close to $1$. Moreover $\Omega < 0$ on
$(1, 1.2336025]$. With Proposition~\ref{prop:strip} it follows that the zero $p_0$ of $\Omega$ in $(1,1.268]$ (Section~\ref{sec:intro}) satisfies $1.2336025<p_0<1.2336027$, and that $\Omega<0$ on $(1,p_0)$.
\end{proposition}
\begin{proof}
Put $\delta = 1 - \lambda$. On the positive axis, the map $r\mapsto\rho = (r + \lambda)/(r + 1)$ sends $(0, \infty)$ onto $(\lambda, 1)$ and
$m_C(0) = \inf_{\lambda < \rho < 1} (1-\lambda)^p (C^p - \rho^p)/Q(\rho)^q$, $Q(\rho) = (1-\rho)(\rho - \lambda)$. Equation~\eqref{eq:GKreal} gives the
exact relations $s_0 (C^2 - 1) = \delta (C - s_0)$ and $C^2 - \lambda = \delta C / s_0$. Hence, as $\delta\to0$, $C \to 1$, $(C^p - 1)/\delta \to pA$, and the
closed form of $K$ becomes $K/\delta = 2 C s_0^{p-2} c_0^{1-q} (C^2 + \lambda)^{q-1} \to 2^q s_0^{p-2} c_0^{1-q}$. At the point
$\rho_* = 1 - s_*\delta$ we have $Q(\rho_*) = s_*(1-s_*)\delta^2$ exactly and $(C^p - \rho_*^p)/\delta \to p(A + s_*)$, so
\[ \limsup_{\delta \to 0} \frac{m_{\GK}(0)}{\delta} \le p\,\frac{A + s_*}{(s_*(1-s_*))^q} . \]
If $\Omega(p) < 0$ then $m_{\GK}(0) < K$ for small $\delta$, so $(*)$ fails on the positive real axis and Proposition~\ref{prop:Q} gives $\|\Pp + \lambda\Pm\|_p > \GK$.
(The value $s_*$ minimizes $s \mapsto (A+s)/(s(1-s))^q$, which tends to $+\infty$ at both ends and has one critical point; any $s$ would do
for the upper bound.)
It remains to determine the sign of $\Omega$. On $[1.001,1.2336025]$ interval arithmetic shows that $\Omega<0$ (Appendix~\ref{app:certificates}).
On $(1,1.001]$ we have $p\,(A+s_*)/(s_*(1-s_*))^q\le p\,2^{p-1}/s_0$ (take $s=1/2$), so
$\Omega < 0$ if $p\,2^{q-1} < s_0^{p-1} c_0^{1-q}$. The left side is at most $0.7081$. By Jordan's inequality $s_0 \ge 2(p-1)/p$, so $s_0^{p-1}\ge(p-1)^{p-1}\ge0.001^{0.001}>0.9931$, since $x^x$ decreases on $(0,1/e)$. Together with $c_0 \ge \cos(0.001\pi)$,
this makes the right side larger than $0.993$, which exceeds $0.7081$. Hence $\Omega<0$ on $(1,1.001]$.
\end{proof}

%% file: sec4b_failure.tex
In this subsection $\lambda\in(-1,1)$; for $p>2$ the statements below hold with $p'$ in place of $p$, by duality (Section~\ref{sec:intro}). We write $\zeta=e^{y+it}$ and $w=(\zeta+\lambda)/(\zeta+1)$, and use $G$, $\Gamma_C$ and $m_C$ as in Section~\ref{subsec:obstacle}, with $C=\GK_p(\lambda)>1$.

\begin{theorem}{Strict inequality at second order}{L}
Let $1<p<2$ and $0 < \lambda < 1$. If
\begin{equation}\label{eq:localfail} \frac{p p'}{4} \sin^2(\pi/p) + \frac{4 \lambda \cos^4(\pi/p)}{(1 + \lambda)^2} > 1 , \end{equation}
then $\|\Pp + \lambda \Pm\|_p > \GK_p(\lambda)$. When $T(p) > 0$, condition \eqref{eq:localfail} is equivalent to $\lambda > \lambda_{\mathrm{loc}}(p)$, with $T$ and $\lambda_{\mathrm{loc}}$ as in Section~\ref{sec:intro}.
\end{theorem}
\begin{proof}
Since $\lambda$ is real, $\Gamma_C(y, -t) = \Gamma_C(y, t)$, so $m_C$ is even and
$m_C(-\theta_0 + s) + m_C(\theta_0 + s) = m_C(\theta_0 - s) + m_C(\theta_0 + s)$; the two angles are $2\pi/p$ apart. By the arch test \eqref{eq:arch} it
suffices to find a small $s \ne 0$ with $m_C(\theta_0 - s) + m_C(\theta_0 + s) < 0$.

On the ray $t = \theta_0$, $G \ge 0$ if and only if $|w| \le C$, and $C = \GK$ is the maximum of $|w|$ on this ray
(Lemma~\ref{lem:E}). With $\ell = \log w$ as a holomorphic function of $u = y + it$, $\ell' = (1 - \lambda)\zeta/((\zeta + \lambda)(\zeta + 1))$, and
$\partial_y \log |w| = \operatorname{Re} \ell' = 0$ if and only if $\operatorname{Re}[(\zeta + \lambda)(\zeta + 1)/\zeta] = 1 + \lambda - c_0 (r + \lambda/r) = 0$,
where $\zeta = r e^{i\theta_0}$. So the contact point is $\zeta_* = r e^{i\theta_0}$ with $r + \lambda/r = \sigma := (1+\lambda)/c_0$, $r > 1$ the larger root (by the uniqueness in Lemma~\ref{lem:E}, $r = r_*$). The sign of $\partial_y\log|w|$ is the sign of $1+\lambda-c_0(r+\lambda/r)$: it is negative, positive, negative across the two positive roots. Thus the smaller root is a minimum and the larger a maximum. Since $1+\lambda-\sigma<0$, the quadratic $r^2-\sigma r+\lambda$ is negative at $r=1$, placing $1$ between the roots.
At the contact point, $\Gamma_C = \partial_y\Gamma_C = 0$ at $(y_*, \theta_0)$, $y_* = \log r$.

We show below that $\partial_y^2\Gamma_C(y_*, \theta_0) > 0$. By the implicit function theorem there is a smooth
branch $y_*(t)$ of $\partial_y\Gamma_C = 0$ near $\theta_0$, and $m_C(t) \le \mu_*(t) := \Gamma_C(y_*(t), t)$ with $\mu_*(\theta_0) = 0$ and
$\mu_*'' = \partial_t^2\Gamma_C - (\partial_t\partial_y\Gamma_C)^2/\partial_y^2\Gamma_C$. The odd terms cancel, so $m_C(\theta_0 - s) + m_C(\theta_0 + s) \le \mu_*''(\theta_0) s^2 + O(s^4)$.
It therefore suffices to prove that \eqref{eq:localfail} implies $\mu_*''(\theta_0) < 0$.

To compute $\mu_*''(\theta_0)$, write $G = \mathcal{P} (e^{pL} - 1)$ with $\mathcal{P} = e^{p\chi}$, $\chi = \log|\zeta + \lambda|$, $L = \log C - \log |w|$.
Both $\chi$ and $L$ are harmonic in $(y, t)$, so $L_{tt} = -L_{yy}$. At the contact, $L = L_y = 0$, hence
$G_t = p\mathcal{P} L_t$, $G_{yy} = p\mathcal{P} L_{yy}$, $G_{ty} = p\mathcal{P} (L_{ty} + p \chi_y L_t)$, $G_{tt} = p\mathcal{P} (L_{tt} + p L_t^2 + 2p \chi_t L_t)$. Since also $G = G_y = 0$
there, $e^{qy}\partial_t^2\Gamma_C = G_{tt}$, $e^{qy}\partial_y^2\Gamma_C = G_{yy}$ and $e^{qy}\partial_t\partial_y\Gamma_C = G_{ty} - q G_t$. Therefore
\begin{equation} \frac{e^{qy_*}\, \mu_*''(\theta_0)}{p\mathcal{P}} = \frac{L_{yy}\,(2p \chi_t L_t + p L_t^2) - L_{yy}^2 - \big(L_{ty} + L_t (p\chi_y - q)\big)^2}{L_{yy}} . \label{eq:schur} \end{equation}

At $\zeta_*$ put $v = r - \lambda/r > 0$. There $(\zeta + \lambda)(\zeta + 1)/\zeta = i s_0 v$, so
$\ell' = -i (1-\lambda)/(s_0 v)$ and $\ell'' = (1 - \lambda)(\zeta - \lambda/\zeta)/(s_0 v)^2$ with $\zeta_* - \lambda/\zeta_* = -c_0 v + i s_0 \sigma$.
Since $L = \log C - \operatorname{Re}\ell$,
\begin{equation}\label{eq:contactvalues} L_t = -\frac{1 - \lambda}{s_0 v}, \quad L_{yy} = \frac{(1-\lambda) c_0}{s_0^2 v} > 0, \quad L_{ty} = \frac{(1 - \lambda)\sigma}{s_0 v^2}, \quad
\chi_y = \frac{1 - (\lambda/r) c_0}{D_1}, \quad \chi_t = -\frac{(\lambda/r) s_0}{D_1}, \end{equation}
with $D_1 = 1 - 2(\lambda/r)c_0 + (\lambda/r)^2$. In particular $\partial_y^2\Gamma_C = e^{-qy} p\mathcal{P} L_{yy} > 0$, as used above.

With $v=r-\lambda/r$ as above, the contact identities give
\[
c_0=\frac{(1+\lambda)r}{r^2+\lambda},\qquad
s_0^2=\frac{(r^2-1)(r^2-\lambda^2)}{(r^2+\lambda)^2},\qquad
D_1=\frac{(r^2-\lambda)(r^2-\lambda^2)}{r^2(r^2+\lambda)}.
\]
Substituting \eqref{eq:contactvalues} into \eqref{eq:schur} first yields
\[
\begin{aligned}
\frac{e^{qy_*}\mu_*''(\theta_0)}{p\mathcal{P}}
={}&\frac{2p\lambda(1-\lambda)}{rvD_1}
+\frac{p(1-\lambda)^2}{s_0^2v^2}
-\frac{(1-\lambda)c_0}{s_0^2v}\\
&-\frac{1-\lambda}{c_0v}
 \left(\frac{\sigma}{v}-p\chi_y+\frac p2\right)^2.
\end{aligned}
\]
Write $X=r^2$ and $\delta=1-\lambda$. The contact identities give \[ \chi_y=\frac{X}{X-\lambda},\qquad \frac{\sigma}{v}-p\chi_y+\frac p2=\left(1-\frac p2\right)\frac{\sigma}{v},\qquad \frac{s_0^2v}{rD_1}=\frac{X-1}{X+\lambda}. \] Hence \[ 2\lambda\frac{s_0^2v}{rD_1}+\delta=\frac{(1+\lambda)(X-\lambda)}{X+\lambda}=c_0v,\qquad c_0^2v^2=(1+\lambda)^2-4\lambda c_0^2. \] The first identity combines the two positive terms above into $p\delta c_0/(s_0^2v)$. Put $B_0=\delta(1+\lambda)^2/(c_0^3s_0^2v^3)>0$. Dividing by $B_0$ then gives \[ \frac{e^{qy_*}\mu_*''(\theta_0)}{p\mathcal{P} B_0}=(p-1)\frac{c_0^4v^2}{(1+\lambda)^2}-s_0^2\left(1-\frac p2\right)^2. \] The second identity and $c_0^2+s_0^2=1$ now yield
\begin{equation}\label{eq:signid}
\frac{e^{qy_*}\mu_*''(\theta_0)}{p\mathcal{P}}
=B_0\left[(p-1)\left(1-\frac{4\lambda c_0^4}{(1+\lambda)^2}\right)
-\frac{p^2s_0^2}{4}\right].
\end{equation}
Thus $\mu_*''(\theta_0)<0$ if and only if
$(pp'/4)s_0^2+4\lambda c_0^4/(1+\lambda)^2>1$, which is \eqref{eq:localfail}.
By Lemma~\ref{lem:Pc}(b), this inequality holds exactly when $\lambda>\lambda_{\mathrm{loc}}(p)$.
\end{proof}

\begin{corollary}{Nondegenerate contact for $\lambda \le 0$}{L0}
Let $1<p<2$ and $-1 < \lambda \le 0$, and let $\mu_*$ be defined as in the proof of Theorem~\ref{thm:L}. Then $\mu_*''(\theta_0) > 0$.
\end{corollary}
\begin{proof}
For $\lambda \le 0$ the map $r \mapsto r + \lambda/r$ increases on $(0, \infty)$, so the contact is unique and $r > 1 > |\lambda|$. All factors in \eqref{eq:signid}
are nonzero, and \eqref{eq:signid} holds for every $\lambda\in(-1,1)$ (the same computation). Now $4\lambda c_0^4/(1 + \lambda)^2 \le 0$, and
$(pp'/4)\sin^2(\pi/p) < 1$: with $u = 1/2 - 1/p \in (-1/2, 1/2) \setminus \{0\}$ this reads $\sin^2(\pi u) > 4u^2$,
which is Jordan's inequality. So the left side of \eqref{eq:localfail} is $<1$, and the bracket in \eqref{eq:signid} equals $(p-1)[1-(pp'/4)s_0^2-4\lambda c_0^4/(1+\lambda)^2]>0$. Since $B_0>0$, this gives $\mu_*''(\theta_0)>0$.
\end{proof}
\noindent So for $\lambda\le0$ the second-order mechanism of Theorem~\ref{thm:L} gives no obstruction, in agreement with Theorem~\ref{thm:C1}. The inequality $(pp'/4)\sin^2(\pi/p)<1$ proved above is used again in the proof of Lemma~\ref{lem:Pc}(b).

\begin{lemma}{The local-threshold exponent}{Pc}
(a) Some $\lambda \in (0, 1)$ satisfies \eqref{eq:localfail} if and only if $\mathcal{F}(p) := pp' - 4(1 + \cos^2(\pi/p)) > 0$, that is, if and only if $p < p_c$ or $p > p_c'$, where
$p_c \in [1.213490304, 1.213490305]$ is the only zero of $\mathcal{F}$ in $(1, 2)$.
\par(b) For $0<\lambda<1$ the left side of \eqref{eq:localfail} is less than $1$, equal to $1$ or greater than $1$ according as $\lambda<\lambda_{\mathrm{loc}}(p)$, $\lambda=\lambda_{\mathrm{loc}}(p)$ or $\lambda>\lambda_{\mathrm{loc}}(p)$. Moreover $0<\lambda_{\mathrm{loc}}(p)\le1$.
\end{lemma}
\begin{proof}
(a) The left side of \eqref{eq:localfail} increases in $\lambda$, with supremum $(pp'/4)s_0^2 + c_0^4$ at $\lambda \to 1$; this exceeds $1$ if and only if
$pp' s_0^2 > 4(1 - c_0^4) = 4 s_0^2 (1 + c_0^2)$, i.e.\ $\mathcal{F} > 0$. Here $T(p)=s_0^2\mathcal F(p)/(4c_0^4)$, so the two functions have the same sign. For the zero set, write $\mathcal{F} = (p - 2)^2/(p-1) - 4\sin^2(\pi(p-2)/(2p))$.
On $(1, 1 + 10^{-6}]$, $\mathcal{F} \ge 1/(p-1) - 8 > 0$, since $(p-2)^2/(p-1)=1/(p-1)+p-3$. On $[3/2, 2)$, with $\eta = 2 - p$ and $x = \pi\eta/(2p) \le \pi/6$,
$\mathcal{F}/\eta^2 \le 1/(p-1) - (\pi/p)^2(1 - x^2/6)^2 \le 2 - (\pi^2/4)(1 - \pi^2/216)^2 < -0.24$. On $[1 + 10^{-6}, 3/2]$ we use interval
arithmetic: $\mathcal{F} > 0$ on $[1 + 10^{-6}, 1.2134]$, $\mathcal{F} < 0$ on $[1.2136, 3/2]$, and on $[1.2134, 1.2136]$, $\mathcal{F}' < 0$ and $\mathcal{F}$ changes sign within the
stated bracket.

(b) Put $x=(1-\lambda)/(1+\lambda)$, so that $4\lambda/(1+\lambda)^2=1-x^2$, and $x$ decreases from $1$ to $0$ as $\lambda$ increases from $0$ to $1$. Since $c_0^4+s_0^2(1+c_0^2)=1$, the left side of \eqref{eq:localfail} minus $1$ equals $c_0^4\,(T(p)-x^2)$. If $T(p)\le0$, this is negative for every $\lambda\in(0,1)$, and $\lambda_{\mathrm{loc}}(p)=1$. If $T(p)>0$, its sign is that of $\sqrt{T(p)}-x$, which is negative, zero or positive according as $\lambda<\lambda_{\mathrm{loc}}(p)$, $\lambda=\lambda_{\mathrm{loc}}(p)$ or $\lambda>\lambda_{\mathrm{loc}}(p)$. Finally, at $x=1$ the identity gives $c_0^4(T(p)-1)=(pp'/4)s_0^2-1<0$, by the proof of Corollary~\ref{cor:L0}; so $T(p)<1$ and $\lambda_{\mathrm{loc}}(p)>0$.
\end{proof}

Let $h(\lambda, p) := m_{\GK}(0) - K$. The positive-axis test is the condition $h(\lambda,p)\ge0$, and the proof of Proposition~\ref{prop:F} estimates $h$. We have $h(0, p) > 0$: by Theorem~\ref{thm:C1}, equality in $(*)$ at $\lambda = 0$ holds
only at $z = e^{\pm i\theta_0}/r_*$, and $r^{-q}G(r)\to+\infty$ as $r\to0$ and as $r\to\infty$ (Section~\ref{subsec:obstacle}). By Proposition~\ref{prop:Q},
$h(\lambda, p) < 0$ implies $\|\Pp + \lambda\Pm\|_p > \GK_p(\lambda)$.

For fixed $1<p<2$, the functions $\lambda\mapsto\GK_p(\lambda)$ and $\lambda\mapsto K$ are continuous on $(-1,1)$.
The coercivity in Section~\ref{subsec:obstacle} is locally uniform in $\lambda$ with $C=\GK_p(\lambda)>\max(1,|\lambda|)$, so the infimum defining $m_{\GK}(0)$ can locally be restricted to a common compact interval in $y$.
Joint continuity of $\Gamma_C(y,0)$ then implies that $\lambda\mapsto m_{\GK}(0)$, and hence $\lambda\mapsto h(\lambda,p)$, is continuous.
For $1<p<p_0$ let $(0,\lambda_1(p)]$ be the largest interval of the form $(0,\lambda]$ on which $h(\cdot,p)\ge0$. It exists, and $\lambda_1(p)<1$, because $h(\cdot,p)$ is continuous, $h(0,p)>0$, and $h(\lambda,p)<0$ for $\lambda$ close to $1$ (proof of Proposition~\ref{prop:F}, since $\Omega(p)<0$).

\begin{proposition}{Strict inequality at the local threshold}{edge}
For every $1 < p < p_c$, $h(\lambda_{\mathrm{loc}}(p), p) < 0$. Consequently $h(\cdot,p)$ has a smallest zero in $(0,\lambda_{\mathrm{loc}}(p))$ (by continuity, $h(0,p)>0$ and Lemma~\ref{lem:Pc}(b)), and
$\|\Pp + \lambda\Pm\|_p > \GK_p(\lambda)$ also at $\lambda = \lambda_{\mathrm{loc}}(p)$.
\end{proposition}
\begin{proof}
Put $\delta = 1 - \lambda$. On the positive axis, $\rho = \lambda + \vartheta(1 - \lambda)$ with $\vartheta \in (0, 1)$ gives
\begin{equation}\label{eq:edgeaxis} m_{\GK}(0) \ \le\ \frac{C^p - \rho^p}{(\vartheta(1 - \vartheta))^q} \qquad \text{for every } \vartheta \in (0, 1) , \end{equation}
since the factor $(1-\lambda)^p$ cancels. We bound the right side of \eqref{eq:edgeaxis} minus $K$, with $K$ in the closed form \eqref{eq:K}, from above at $\lambda = \lambda_{\mathrm{loc}}(p)$,
in three ranges of $p$.

(a) For $p \in [1 + 10^{-6}, 1.2134]$ we use interval arithmetic on cells in $p$, with a value of $\vartheta$ chosen in each cell. The quantities are written in
closed forms in $a = \pi/p'$ that avoid cancellation, for example $d=\sqrt{T(p)}$, written as $d^2 = \sin^2 a\,(pp'/4 - 1 - \cos^2 a)/\cos^4 a$, and
$\lambda_{\mathrm{loc}} = (1 - d)/(1 + d)$. Every cell gives an upper bound $<0$; the domains and precision are in Appendix~\ref{app:certificates}, and the programs in~\cite{Support}.

(b) For $p\in(1,1+10^{-6}]$, Lemma~\ref{lem:endpoint} gives
$h(\lambda_{\mathrm{loc}}(p),p)<-1.88<0$.

(c) Let $p \in [1.2134, p_c)$. As $p \uparrow p_c$, we have $\lambda_{\mathrm{loc}}(p) \to 1$ and $h \to 0$, so we rescale. With $\rho = 1 - s\delta$ ($s \in (0,1)$ fixed),
\eqref{eq:edgeaxis} gives $h \le \delta\, g(\delta, p, s)$, where
\[ g = \frac{Z_1 + s\, \psi_p(s\delta)}{(s(1-s))^q} - \frac{K}{\delta}, \qquad Z_1 = \frac{C^p - 1}{C - 1}\cdot\frac{C - 1}{\delta}, \qquad
\psi_p(x) = \frac{1 - (1-x)^p}{x} . \]
Here $(C-1)/\delta=(C-s_0)/(s_0(C+1))$, by $s_0(C^2-1)=\delta(C-s_0)$; the right side is regular at $\delta=0$. Both removable quotients, $(C^p-1)/(C-1)$ and $\psi_p(s\delta)$, equal $p\,\xi^{p-1}$ for some $\xi$ between their endpoints
(mean value theorem), so $\delta = 0$ may lie inside a cell. The quotient $K/\delta$ is regular at $\delta = 0$. Interval arithmetic gives $g < 0$ for
$(p, \delta) \in [1.2134, 1.2134904] \times [0, 0.03]$ with $s = 1371/5000$ (at $\delta = 0$, $g=p(A+s)/(s(1-s))^q-2^qs_0^{p-2}c_0^{1-q}$,
whose minimum over $s$ is $\Omega(p)$). Interval arithmetic also gives $T(p)\le0.015^2$ on $[1.2134,1.2134904]$ (Appendix~\ref{app:certificates}); so for $1.2134\le p<p_c$ we have $0<T(p)$, $d=\sqrt{T(p)}\le0.015$ and $1-\lambda_{\mathrm{loc}}(p)=2d/(1+d)\le2d\le0.03$. Since
$p_c < 1.2134904$, this covers $[1.2134, p_c)$.
\end{proof}

%% file: sec5_sharp_inequality.tex
\subsection{The M\"obius transformation and ellipses}\label{subsec:mobius}
Throughout Sections~\ref{subsec:mobius}--\ref{subsec:proofsC1B} we assume $1 < p < 2$ and $\lambda \in [-1, 1)$, and we put $\mu = -\lambda$ and $C = \GK_p(\lambda)$; $K$ is given by \eqref{eq:K}. Put $\varepsilon=2q-1=p-1\in(0,1)$, and, for $\theta \in (0, \pi)$, write $s_1 = \sin((1-q)\theta)$ and $s_2 = \sin(q\theta)$; below, $\theta$ will be the argument of $Q$. As in Section~\ref{sec:real}, powers are principal; note that $x\mapsto\operatorname{Re}x^q$ is nondecreasing on $\mathbb R$, since $\cos(q\pi)<0$.

For $z \ne -1$ let $w = (1 + \lambda z)/(1 + z)$, a bijection of $\mathbb{C} \setminus \{-1\}$ onto
$\mathbb{C} \setminus \{\lambda\}$ with $\operatorname{Im} w = -(1-\lambda)\operatorname{Im} z/|1+z|^2$. From $w - \lambda = (1-\lambda)/(1+z)$ and
$1 - w = (1-\lambda)z/(1+z)$,
\[ Q := (w - \lambda)(1 - \bar w) = \frac{(1-\lambda)^2\, \bar z}{|1+z|^2} , \qquad
   \operatorname{Re} Q^q = \frac{(1-\lambda)^p \operatorname{Re} z^q}{|1+z|^p} , \qquad
   \mathcal{D}_C(z) = \frac{|1+z|^p}{(1-\lambda)^p}\, \Phi(w) , \tag{5.1}\label{eq:mob} \]
with $\Phi(w) := (1-\lambda)^p (C^p - |w|^p) - K \operatorname{Re} Q(w)^q$, as $|w| = |1 + \lambda z|/|1+z|$. For $w = \rho e^{i\phi}$ (the angle $\phi$ is unrelated to the function $\varphi$ of Definition~\ref{def:qsub}),
$Q = -(\rho^2 + \lambda) + (1+\lambda)\rho\cos\phi
+ i(1-\lambda)\rho\sin\phi$ runs over an ellipse $E_\rho$ (center $-(\rho^2 + \lambda)$, semi-axes $(1 \pm \lambda)\rho$). With
$f_\rho(\phi) := \operatorname{Re} Q(\rho e^{i\phi})^q$ and $Q(\bar w) = \overline{Q(w)}$,
\[ \min_{|w| = \rho} \Phi = (1-\lambda)^p (C^p - \rho^p) - K \max_{0 \le \phi \le \pi} f_\rho(\phi) . \tag{5.2}\label{eq:circ} \]

For $\phi \in (0, \pi)$, $\operatorname{Im} Q > 0$ and $f_\rho$ is smooth; we locate its critical points. Let $\theta := \arg Q \in (0, \pi)$,
$\omega := (1-q)\theta$ and $v := e^{i\omega} + \lambda e^{-i\omega} = (1+\lambda)\cos\omega + i(1-\lambda)\sin\omega$. Since $dQ/d\phi =
i(w - \lambda\bar w)$, $Q^{q-1} = |Q|^{q-1}e^{-i\omega}$, $z = r e^{-i\theta}$ by \eqref{eq:mob}, and $w - \lambda\bar w = (1-\lambda)[1 + \lambda r^2 +
(1+\lambda)\bar z]/|1+z|^2$,
\[ f_\rho'(\phi) = -q|Q|^{q-1}\operatorname{Im}(\bar v w) = -\frac{q(1-\lambda)|Q|^{q-1}}{|1+z|^2}\, D(\theta, r) , \qquad
   D(\theta, r) := (1+\lambda)\, r\, s_2 - (1 + \lambda r^2)\, s_1 . \tag{5.3}\label{eq:D} \]
As $v$ and $w$ lie in the upper half-plane, $f_\rho'(\phi) = 0$ if and only if $w = \tau v$ with $\tau = \rho/|v| > 0$, if and only if
$D(\theta, r) = 0$. At such a point, with $|v|^2 = 1 + \lambda^2 + 2\lambda\cos 2\omega$,
\[ |Q|\sin\theta = (1-\lambda)\operatorname{Im} w = (1-\lambda)^2\tau\sin\omega , \quad \rho = \tau|v| , \quad
   w - \lambda\bar w = (1-\lambda^2)\tau e^{i\omega} , \quad \operatorname{Re}\big[e^{-i\omega}(w + \lambda\bar w)\big] = \tau|v|^2 . \tag{5.4}\label{eq:curveid} \]

The critical points lie on one curve. Fix $\theta \in (0, \pi)$; then $0 < s_1 < s_2$, as $s_2 - s_1 = 2\cos(\theta/2)\sin(\varepsilon\theta/2)$.
For $\lambda > -1$, $D(\theta, 0) = -s_1 < 0 < (1+\lambda)(s_2 - s_1) = D(\theta, 1)$ and $\partial_r D = (1+\lambda)s_2 - 2\lambda r s_1 > 0$ on $[0, 1]$
(if $\lambda > 0$ use $s_2 > s_1$), so $D(\theta, \cdot)$ has exactly one zero $R(\theta) \in (0, 1)$; for $\lambda = -1$, $D = -(1 - r^2)s_1$. In
both cases
\[ R = \frac{2s_1}{(1+\lambda)s_2 + \sqrt{(1+\lambda)^2 s_2^2 - 4\lambda s_1^2}} , \]
with discriminant $\ge (1-\lambda)^2 s_1^2 > 0$; so
$R$ is real-analytic, $R(\pi^-) = 1$, and $r_0 := R(0^+) \in (0, 1]$. For $\lambda = 0$, $D(\theta,\cdot)$ is linear. For $\lambda \ne 0$ its zeros have product
$1/\lambda$: for $\lambda < 0$ the other zero is negative; for $\lambda > 0$ the other one, $1/(\lambda R)$, gives the image of
$R e^{-i\theta}$ under the inversion $z \mapsto 1/(\lambda\bar z)$ of Lemma~\ref{lem:I}. The \emph{critical curve} is $z_\theta := R(\theta)e^{-i\theta}$,
$0 < \theta < \pi$; put $w(\theta) := w(z_\theta)$ and $\rho(\theta) := |w(\theta)|$. So the critical points of $f_\rho$ in $(0, \pi)$ are the points
$w(\theta)$ with $\rho(\theta) = \rho$ and, for $\lambda > 0$, their inversion images $\lambda/\overline{w(\theta)}$ with $\lambda/\rho(\theta) = \rho$.
On the critical curve, with $r = R(\theta)$, $A_{\theta} := |1 + z_\theta|^2 = 1 + 2r\cos\theta + r^2$ and $B := |1 + \lambda z_\theta|^2$,
\[ \begin{aligned} |Q| &= \frac{(1-\lambda)^2 r}{A_{\theta}} , \quad \rho^2 = \frac{B}{A_{\theta}} , \quad \tau = \frac{r\sin\theta}{A_{\theta} s_1} , \quad 2\tau\cos\omega - 1 = \frac{Y}{A_{\theta} s_1} , \\
   Y &:= 2rs_2 - (1 + r^2)s_1 = (1-\lambda)\,r\,(s_2 - rs_1) > 0 . \end{aligned}\tag{5.5}\label{eq:dict} \]
The third identity follows from \eqref{eq:curveid}; the fourth from $2\sin\theta\cos((1-q)\theta) = \sin((2-q)\theta) + s_2$ and
$2\cos\theta\, s_1 = \sin((2-q)\theta) - s_2$; the last from $D = (rs_2 - s_1) + \lambda r(s_2 - rs_1) = 0$ and $r \le 1$.

\begin{lemma}{Strict maxima on the ellipses}{A}
At every critical point of $f_\rho$ in $(0, \pi)$,
\[ f_\rho'' = q |Q|^{q-2} \tau^2 (1-\lambda)^2 \Big[ (1-q)(1+\lambda)^2 \cos(q\theta) - |v|^2\, \frac{\sin\omega}{\sin\theta} \Big] < 0 . \tag{5.6}\label{eq:fsecond} \]
\end{lemma}
\begin{proof}
By \eqref{eq:curveid}, $Q^{q-1}Q' = i(1 - \lambda^2)\tau|Q|^{q-1}$ is purely imaginary, and $Q'' = -(w + \lambda\bar w)$. So $f_\rho'' =
\operatorname{Re}[q(q-1)(Q^{q-1}Q')^2/Q^q + qQ^{q-1}Q''] = q(1-q)|Q|^{q-2}\tau^2(1-\lambda^2)^2\cos(q\theta) - q|Q|^{q-1}\tau|v|^2$, and
$|Q| = (1-\lambda)^2\tau\sin\omega/\sin\theta$ gives the formula. If $\theta \ge \theta_0$, then $q\theta \in [\pi/2, \pi)$ and the bracket is
negative. Let $\theta < \theta_0$.
\emph{Case $\lambda \le 0$.} Here $|v|^2 \ge (1+\lambda)^2$, and $\sin\omega - (1-q)\cos(q\theta)\sin\theta = q\sin\theta\cos(q\theta) -
\cos\theta\sin(q\theta) > 0$: for $\theta \ge \pi/2$ both terms are $\ge 0$, the first $> 0$; for $\theta < \pi/2$ it says $\tan(q\theta)/(q\theta) <
\tan\theta/\theta$, which holds because $y\mapsto\tan y/y$ increases on $(0,\pi/2)$. So $(1-q)(1+\lambda)^2\cos(q\theta)\sin\theta \le (1+\lambda)^2\sin\omega \le |v|^2\sin\omega$, the
first inequality strict if $\lambda > -1$, the second if $\lambda = -1$.
\emph{Case $\lambda > 0$.} As $|v|^2 > (1+\lambda)^2\cos^2\omega$, it suffices that $g := \cos^2\omega\sin\omega - (1-q)\cos(q\theta)\sin\theta \ge 0$.
By $\cos^2\omega\sin\omega = (\sin\omega + \sin 3\omega)/4$, $2\sin\theta\cos(q\theta) = \sin((1+q)\theta) + \sin\omega$ and $\sin 3\omega -
\sin((1+q)\theta) = -2\cos((2-q)\theta)\sin((2q-1)\theta)$, we get $4g = J(\theta) := 2(2q-1)\sin\theta\cos(q\theta) - 2\cos((2-q)\theta)
\sin((2q-1)\theta)$. On $(0, \theta_0)$, $\sin\theta$, $\cos(q\theta)$, $\sin((2q-1)\theta) > 0$. If $\theta \ge \pi/(2(2-q))$, then $(2-q)\theta \in [\pi/2, 3\pi/2)$
(as $(2-q)\theta_0 = \pi/q - \pi/2$): both terms of $J$ are $\ge 0$, the first $> 0$. If $\theta < \pi/(2(2-q))$, then $J(0) = 0$ and $J' =
(1-q)[2(2q-1)\sin\theta\sin(q\theta) + 6\sin((2-q)\theta)\sin((2q-1)\theta)] > 0$, all angles lying in $(0, \pi)$. So $J > 0$.
\end{proof}

We record three consequences of Lemma~\ref{lem:A}.
(E1) For each $\rho > 0$, $f_\rho$ has at most one critical point in $(0, \pi)$: all are strict local maxima, and
between two of them there would be an interior minimum. (E2) $\rho(\theta)$ is continuous, injective by (E1), and $\rho \to \infty$ as
$\theta \to \pi$ ($z_\theta \to -1$); so $\rho$ increases strictly from $\rho_0 := \rho(0^+) = (1 + \lambda r_0)/(1 + r_0) \in [0, 1)$ to $\infty$, and
$\rho' > 0$ since $\theta$ is a smooth function of $\rho$ (implicit function theorem, $f_\rho'' \ne 0$) and $\rho'(\theta)\,\theta'(\rho) = 1$. If $\lambda > 0$, $r_0 \le 1$ gives
$\rho_0 \ge (1+\lambda)/2 > \sqrt\lambda$, so the inversion images lie on circles $\rho = \lambda/\rho(\theta) < \sqrt\lambda < \rho_0$: the critical curve and its inversion images
never share a circle. (E3) If $\rho > \rho_0$, $f_\rho$ has exactly one critical point $\phi_c \in (0, \pi)$, at $w(\theta)$ with $\rho(\theta) = \rho$;
$f_\rho' > 0$ on $(0, \phi_c)$, $f_\rho' < 0$ on $(\phi_c, \pi)$, and $\max_{[0,\pi]} f_\rho$ is attained only at $\phi_c$. If $\rho \le \rho_0$ (and
$\rho \ge \sqrt\lambda$ when $\lambda > 0$), $f_\rho$ is monotone on $[0, \pi]$ (by (E2) no critical point of $f_\rho$ lies on such a circle: the critical curve has $\rho(\theta)>\rho_0$ and its inversion images have $\rho<\sqrt\lambda$), and $Q(\rho) - Q(-\rho) = 2(1+\lambda)\rho \ge 0$ (both real) gives
$\max f_\rho = f_\rho(0)$, at $w = \rho$.

\subsection{\texorpdfstring{The function $K_f$}{The function Kf}}\label{subsec:Kf}
On the critical curve put $\Lambda(\theta) := \Phi(w(\theta))/(1-\lambda)^p = C^p - \rho(\theta)^p - K\operatorname{Re} z_\theta^q/|1 + z_\theta|^p
= \mathcal{D}_C(z_\theta)/|1 + z_\theta|^p$. In the upper half-plane, $\partial_{\bar w} Q = \lambda - w$ and $\partial_w Q = 1 - \bar w$ give $(\partial_x + i\partial_y)\operatorname{Re} Q^q =
q[Q^{q-1}(\lambda - w) + \overline{Q^{q-1}}(1 - w)] = q|Q|^{q-1}(v - 2w\cos\omega)$, and the gradient of $|w|^p$ is $p|w|^{p-2}w$. On the
critical curve $w = \tau v$, so $\nabla\Phi(w(\theta)) = q|Q|^{q-1}(2\tau\cos\omega - 1)\,(K - K_f(\theta))\, v$ with
\[ K_f(\theta) := \frac{2(1-\lambda)^p\rho^{p-2}\,\tau\,|Q|^{1-q}}{2\tau\cos\omega - 1}
   = \frac{2(1-\lambda)^2 \sin\theta\; r^{2-q} B^{q-1}}{Y} \qquad (r = R(\theta)), \tag{5.7}\label{eq:Kfz} \]
the second form by \eqref{eq:dict}; $K_f$ contains neither $C$ nor $K$. By \eqref{eq:dPhi} below, $K_f(\theta)$ is the value of $K$ at which $\Lambda$ is stationary at $\theta$. Since $\operatorname{Re}(\bar v w') = (\rho^2)'/(2\tau)$,
\[ \frac{d}{d\theta}\Phi(w(\theta)) = \operatorname{Re}\big(\overline{\nabla\Phi}\, w'\big)
   = q|Q|^{q-1}(2\tau\cos\omega - 1)\,\frac{\rho\rho'}{\tau}\,\big(K - K_f(\theta)\big) , \tag{5.8}\label{eq:dPhi} \]
and by \eqref{eq:dict} and (E2), $\Lambda'(\theta) = c(\theta)\,(K - K_f(\theta))$ with $c(\theta) > 0$.

\begin{lemma}{The contact point}{contact}
We have $\rho(\theta_0) = C$, $\Lambda(\theta_0) = 0$ and $K_f(\theta_0) = K$. Moreover $z_* := z_{\theta_0} = 1/\zeta_*$ with $\zeta_*=r_*e^{i\theta_0}$ (Lemma~\ref{lem:E}), so $|z_*| = 1/r_*$.
\end{lemma}
\begin{proof}
At $\theta = \theta_0$ we have $\sin\omega = c_0$ and $\cos\omega = s_0$. As $\theta_0 = \arg Q$, $s_0\operatorname{Re} Q = -c_0\operatorname{Im} Q$; with
$Q = -(\rho^2 + \lambda) + (1+\lambda)\operatorname{Re} w + i(1-\lambda)\operatorname{Im} w$ and $w = \tau v$ this is $(\rho^2 + \lambda)s_0 = \tau|v|^2 =
\rho|v|$, where $|v|^2 = (1+\lambda)^2 s_0^2 + (1-\lambda)^2 c_0^2$. Squaring, $s_0^2(\rho^2 - 1)(\rho^2 - \lambda^2) = (1-\lambda)^2 c_0^2\rho^2$:
this is \eqref{eq:GK} for the ratio $\lambda$, with $X = \rho^2$; its roots are $C^2$ and $\lambda^2/C^2$. The second is excluded: for $\lambda \le 0$ it gives
$\rho^2 + \lambda = \mu(\mu/C^2 - 1) \le 0 < \rho|v|/s_0$, with equality on the left only for $\lambda = 0$, where the second root
$\rho = 0$ is excluded since $\rho(\theta_0) > \rho_0 > 0$ by (E2); for $\lambda > 0$, $\rho(\theta_0) > \rho_0 > \sqrt\lambda > \lambda/C$ by (E2). So
$\rho(\theta_0) = C$, and $\Lambda(\theta_0) = 0$ as $\operatorname{Re} z_*^q = |z_*|^q\cos(q\theta_0) = 0$. Next, $\tau = \rho^2/((\rho^2 + \lambda)s_0)
= C^2/((C^2 + \lambda)s_0)$, $|Q| = (1-\lambda)^2\tau c_0/s_0$ by \eqref{eq:curveid}, and $2\tau s_0 - 1 = (C^2 - \lambda)/(C^2 + \lambda)$; in
\eqref{eq:Kfz}, with the first form of \eqref{eq:K}, $K_f(\theta_0)/K = (1-\lambda)C/(s_0(C^2 - \lambda)) = 1$ by \eqref{eq:GKreal}. Finally,
$|\zeta|^p \mathcal{D}_C(1/\zeta) = C^p|\zeta + 1|^p - |\zeta + \lambda|^p$ on $\arg\zeta = \theta_0$; it vanishes at $1/z_*$, so Lemma~\ref{lem:E} gives $1/z_* = \zeta_*$.
\end{proof}

\begin{lemma}{Inversion}{I}
Let $0 < \lambda < 1$, $z \ne 0$ and $z' := 1/(\lambda\bar z)$. Then
\[ \mathcal{D}_C(z) - \lambda^q|z|^p \mathcal{D}_C(z') = (C^p + \lambda^q)\big(|1+z|^p - \lambda^{-q}|1 + \lambda z|^p\big) , \]
which is positive exactly when
$|z| > 1/\sqrt\lambda$, i.e.\ when $|w| < \sqrt\lambda$. So $\mathcal{D}_C \ge 0$ on $\{|z| \le 1/\sqrt\lambda\}$ implies $\mathcal{D}_C > 0$ on $\{|z| > 1/\sqrt\lambda\}$.
In the $w$-plane, $z \mapsto z'$ is $w \mapsto \lambda/\bar w$.
\end{lemma}
\begin{proof}
Insert $|1 + z'| = |1 + \lambda z|/(\lambda|z|)$, $|1 + \lambda z'| = |1+z|/|z|$ and $\operatorname{Re} z'^q = \operatorname{Re} z^q/(\lambda^q|z|^p)$
($\arg z' = \arg z$, $|z'| = 1/(\lambda|z|)$) in $\mathcal{D}_C(z')$. The sign follows from $|1 + \lambda z|^2 - \lambda|1+z|^2 = (1-\lambda)(1 - \lambda|z|^2)$;
if $|z| > 1/\sqrt\lambda$, then $|z'| < 1/\sqrt\lambda$ and $\mathcal{D}_C(z) > \lambda^q|z|^p\mathcal{D}_C(z') \ge 0$. Finally $w(z') = \lambda(1 + \bar z)/(1 + \lambda\bar z)$.
\end{proof}

%% file: sec5d_monotone.tex
\subsection{\texorpdfstring{Monotonicity of $K_f$}{Monotonicity of Kf}}\label{sec:monotone}
In this subsection we assume $-1<\lambda<1$; the endpoint $\lambda=-1$ is treated directly in the proof of Theorem~\ref{thm:C1}.
Fix $\theta \in (0, \pi)$ and put the angles $a = \theta/2$, $b = \varepsilon a$ (so $a + b = q\theta$, $a - b = (1-q)\theta$). On the critical curve the
radius $r = R(\theta) \in (0,1)$ is written as $r = \sin(\gamma - b)/\sin(\gamma + b)$ with $\gamma \in (b, \pi/2)$, and $X := \cos 2\gamma$.
Write $D=(rs_2-s_1)+\lambda r(s_2-rs_1)$. With $r=\sin(\gamma-b)/\sin(\gamma+b)$, product-to-sum gives $s_1-rs_2=\sin2b\,\sin(a-\gamma)/\sin(\gamma+b)$ and $s_2-rs_1=\sin2b\,\sin(\gamma+a)/\sin(\gamma+b)$, so $D=0$ becomes
\[ \mu = -\lambda = \frac{\sin(\gamma - a)\sin(\gamma + b)}{\sin(\gamma + a)\sin(\gamma - b)} . \tag{5.9}\label{eq:gamma} \]
Hence $\lambda < 0$ for $\gamma > a$, $\lambda = 0$ at $\gamma = a$, and $\lambda > 0$ for $\gamma < a$. The identities \[ \begin{aligned} \lambda r&=-\frac{\sin(\gamma-a)}{\sin(\gamma+a)},\qquad s_2-rs_1=\frac{\sin(\gamma+a)\sin2b}{\sin(\gamma+b)},\\ |1+\lambda z_\theta|&=\frac{\sin2a}{\sin(\gamma+a)} \end{aligned} \] follow from \eqref{eq:gamma}, the formula for $r$ and the sine addition formulas; the last identity follows by squaring, since both sides are positive. Inserting them into the second form of \eqref{eq:Kfz} for
$K_f$ gives $K_f = 2(1 + \mu) \exp L(a, \gamma)$ with $L = (1-q)\log\sin(\gamma - b) + q \log\sin(\gamma + b) + \varepsilon \log\sin 2a
- \varepsilon\log\sin(\gamma + a) - \log \sin 2b$. With $u_1 = \theta$, $u_2 = \varepsilon\theta$, $u_3 = (1-\varepsilon)\theta$ let
\[ \begin{aligned} \Pi(X) = {}& -(1-\varepsilon)^2 \sin u_1 \sin u_2\, X^2 + 2\varepsilon \sin u_3 (\sin u_1 - \sin u_2)\, X \\
 &+ (1 + \varepsilon^2)\sin u_1 \sin u_2 - 2\varepsilon \sin u_1 \sin u_2 \cos u_3 - 2\varepsilon \sin^2 u_3 . \end{aligned} \]

\begin{lemma}{Sign formula}{signformula}
Along the level set $\lambda = \mathrm{const}$ of \eqref{eq:gamma}, for every $\lambda \in (-1, 1)$,
\[ \frac{d \log K_f}{da} = \frac{\Pi(X)}{2 \sin\theta \, \sin(\varepsilon\theta)\, \sin(a - b)\,[\cos(a - b) - X \cos(a + b)]} , \]
and the denominator is positive. Hence $K_f$ increases exactly where $\Pi(X) > 0$.
\end{lemma}
\begin{proof}
First suppose $\lambda\ne0$. Let $M = \log|\sin(\gamma - a)| + \log\sin(\gamma + b) - \log\sin(\gamma + a) - \log\sin(\gamma - b)$, so the level set is $M = \log|\mu|$ and, by implicit differentiation along it,
$d\log K_f/da = \mathcal E/M_\gamma$ with $\mathcal E = L_a M_\gamma - L_\gamma M_a$. With $p$ fixed and $b=\varepsilon a$, differentiation gives \[ \begin{aligned} L_a&=\varepsilon\big[q\cot(\gamma+b)-(1-q)\cot(\gamma-b)-\cot(\gamma+a)+2\cot2a-2\cot2b\big],\\ L_\gamma&=(1-q)\cot(\gamma-b)+q\cot(\gamma+b)-\varepsilon\cot(\gamma+a),\\ M_a&=-\cot(\gamma-a)-\cot(\gamma+a)+\varepsilon\big[\cot(\gamma+b)+\cot(\gamma-b)\big],\\ M_\gamma&=\cot(\gamma-a)+\cot(\gamma+b)-\cot(\gamma+a)-\cot(\gamma-b). \end{aligned} \] To clear the cotangents, put \[ \begin{aligned} U&=\sin(\gamma-a)\sin(\gamma+a)=\frac{\cos2a-X}{2},\\ V&=\sin(\gamma-b)\sin(\gamma+b)=\frac{\cos2b-X}{2},\\ N&=\sin2a\,V-\sin2b\,U,\qquad S=UV. \end{aligned} \] Cotangent sums and differences give \[ \begin{aligned} SM_\gamma&=N,&SM_a&=(\varepsilon U-V)\sin2\gamma,\\ SL_\gamma&=\tfrac12[(U-\varepsilon V)\sin2\gamma+\varepsilon N],\\ SL_a&=\tfrac\varepsilon2[(\varepsilon U-V)\sin2\gamma+N]+2\varepsilon UV(\cot2a-\cot2b). \end{aligned} \] In $S^2\mathcal E=(SL_a)(SM_\gamma)-(SL_\gamma)(SM_a)$ the terms $\pm\tfrac\varepsilon2(\varepsilon U-V)N\sin2\gamma$ cancel. Since $\sin^22\gamma=1-X^2$, \[ \mathcal ES=\frac{\varepsilon N^2-(U-\varepsilon V)(\varepsilon U-V)(1-X^2)}{2UV}+2\varepsilon(\cot2a-\cot2b)N. \]
Write the first term as $\Pi_1(X)/2$, where $\Pi_1:=[\varepsilon N^2-(U-\varepsilon V)(\varepsilon U-V)(1-X^2)]/(UV)$. Its numerator vanishes where $U=0$ and where $V=0$: there $1-X^2$ equals $\sin^22a$, respectively $\sin^22b$, and $N$ equals $V\sin2a$, respectively $-U\sin2b$. So $\Pi_1$ is a quadratic polynomial in $X$. Its leading coefficient is $-(1-\varepsilon)^2$, and at $X=\pm1$ one finds $\Pi_1(\pm1)=4\varepsilon\sin^2(a-b)=2\varepsilon(1-\cos u_3)$. Hence $\Pi_1(X)=-(1-\varepsilon)^2X^2+1+\varepsilon^2-2\varepsilon\cos u_3$. Since $\sin2a\sin2b(\cot2a-\cot2b)=-\sin u_3$ and $2N=\sin u_3-(\sin u_1-\sin u_2)X$, this gives $2\sin u_1\sin u_2\,\mathcal ES=\Pi(X)$. From
$\cot x - \cot y = \sin(y - x)/(\sin x \sin y)$,
$M_\gamma = \sin(a - b)\,[\sin(\gamma + a)\sin(\gamma + b) + \sin(\gamma - a)\sin(\gamma - b)]/S = \sin(a - b)[\cos(a-b) - X\cos(a+b)]/S$.
The factor $S$ cancels. Finally, $\cos(a - b) + \cos(a + b) = 2\cos a\cos b$ and $\cos(a - b) - \cos(a + b) = 2\sin a \sin b$ are positive, so
$\cos(a - b) - X\cos(a + b) > 0$ for $|X| \le 1$. For $\lambda=0$ we pass to the limit in the final identity. The explicit root $R(\theta)$ in Section~\ref{subsec:mobius} is real-analytic in $\lambda$ near zero, and $K_f$ is positive and real-analytic there for each $0<\theta<\pi$.
The coordinate $\gamma$ also varies smoothly: the derivative of $\sin(\gamma-b)/\sin(\gamma+b)$ with respect to $\gamma$ is $\sin(2b)/\sin^2(\gamma+b)>0$.
Thus both sides of the formula in Lemma~\ref{lem:signformula} extend continuously to $\lambda=0$, where its denominator remains strictly positive.
\end{proof}

As in Section~\ref{subsec:mobius}, let $\omega = (1-q)\theta$. Then $\omega \in (0, \pi/(m+1))$, where $m := q/(1-q) = p/(2-p) > 1$, so that $q\theta = m\omega$. Put
\[ \Psi_m(\omega) := \frac{m^2 \sin^2\omega - \sin^2(m\omega)}{\sin^4 \omega} , \qquad
   W(\theta) := (1-\varepsilon)^2 \sin\theta \sin(\varepsilon\theta) - \varepsilon \sin^2((1-\varepsilon)\theta) . \]

\begin{lemma}{One-variable form}{onevar}
On the critical curve at parameter $\lambda \in (-1, 1)$, $K_f'(\theta)$ has the sign of $4(m^2-1)\lambda/(1+\lambda)^2-\Psi_m(\omega)$. In particular, $K_f$ increases at $\theta$ if and only if
\[ \Psi_m(\omega) \;<\; \frac{4 (m^2 - 1)\, \lambda}{(1 + \lambda)^2} . \]
\end{lemma}
\begin{proof}
Put $c_q = \cos(q\theta)$, $c_{\omega} = \cos\omega > 0$, $W_0 = (1-\varepsilon)^2 \sin\theta\sin(\varepsilon\theta)$. Using
$c_{\omega}^2 - c_q^2 = \sin\theta \sin(\varepsilon\theta)$, $\sin u_3\, c_q/c_{\omega} = \sin u_1 - \sin u_2$ and, for the constant term, $\sin^2u_3=\sin^2u_1+\sin^2u_2-2\sin u_1\sin u_2\cos u_3$, one checks, by comparing the coefficients of $X^2$, $X$ and $1$, the identity
\[ \Pi(X) = \frac{W}{c_{\omega}^2}\,(c_q^2 + c_{\omega}^2 - 2c_qc_{\omega}X) - W_0 \Big(X - \frac{c_q}{c_{\omega}}\Big)^2 . \tag{5.10}\label{eq:Pi} \]
Let $\sigma = \sqrt{1 - X^2}\,\sin\omega$ and $\nu = c_q - Xc_{\omega}$. Since $\cos(2\gamma \mp \omega) = Xc_{\omega} \pm \sigma$, \eqref{eq:gamma} reads
$\mu = (\nu - \sigma)/(\nu + \sigma)$, i.e.\ $\nu = ((1-\lambda)/(1+\lambda))\,\sigma$; here $\nu + \sigma =
2\sin(\gamma + a)\sin(\gamma - b) > 0$. Then $c_q^2 + c_{\omega}^2 - 2c_qc_{\omega}X = \nu^2 + \sigma^2\cot^2\omega$,
$c_q/c_{\omega} - X = \nu/c_{\omega}$ and $W_0 - W = \varepsilon\sin^2 2\omega$, so \eqref{eq:Pi} becomes
\[ \Pi(X) = \frac{\sigma^2 \cot^2\omega}{c_{\omega}^2}\,\Big[\, W - 4\varepsilon\Big(\frac{1-\lambda}{1+\lambda}\Big)^2 \sin^4\omega \,\Big] . \]
With $\theta = (m+1)\omega$, $\varepsilon\theta = (m-1)\omega$, $(1-\varepsilon)\theta = 2\omega$ and $\sin((m+1)\omega)\sin((m-1)\omega) =
\sin^2(m\omega) - \sin^2\omega$ one finds $W/(4\varepsilon \sin^4\omega) = 1 - \Psi_m(\omega)/(m^2 - 1)$. Since $1 - (1-\lambda)^2/(1+\lambda)^2 =
4\lambda/(1+\lambda)^2$, the sign of $\Pi$ is the sign of $4(m^2-1)\lambda/(1+\lambda)^2 - \Psi_m(\omega)$, and the lemma follows from Lemma~\ref{lem:signformula}.
\end{proof}

\begin{lemma}{Monotonicity for $\lambda \le 0$}{Bneg}
For every $1 < p < 2$ and $\lambda \in (-1, 0]$, $K_f$ is strictly decreasing on $(0, \pi)$.
\end{lemma}
\begin{proof}
The right side in Lemma~\ref{lem:onevar} is $\le 0$, while $\Psi_m(\omega) > 0$: since $\sin x / x$ decreases on $(0, \pi)$ and
$\omega < m\omega < \pi - \omega$, we have $0 < \sin(m\omega) < m \sin\omega$ (the first inequality as $m\omega < \pi$).
\end{proof}

\begin{lemma}{Monotonicity for $p \ge 3 - \sqrt3$}{Bplus}
If $3 - \sqrt 3 \le p < 2$, then $K_f$ is strictly decreasing on $(0, \pi)$ for every $\lambda \in (-1, 1)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:onevar} and $4\lambda/(1+\lambda)^2 < 1$ it suffices to show that $\Psi_m \ge m^2 - 1$, that is, $W \le 0$ on $(0,\pi)$. All of
$\theta$, $\varepsilon\theta$, $(1-\varepsilon)\theta$ lie in $(0, \pi)$; by $\sin y = y\prod_n (1 - y^2/(n\pi)^2)$ and $\log(1-u) = -\sum_k u^k/k$,
with $\xi_n = \theta/(n\pi) \in (0,1)$,
\[ \log \frac{\varepsilon \sin^2((1-\varepsilon)\theta)}{(1-\varepsilon)^2 \sin\theta \sin(\varepsilon\theta)}
 = \sum_{n \ge 1}\sum_{k \ge 1} \frac{\xi_n^{2k}}{k}\,\big[1 + \varepsilon^{2k} - 2(1-\varepsilon)^{2k}\big] \]
(the prefactors $\varepsilon(1-\varepsilon)^2\theta^2$ cancel). The $k = 1$ bracket is $-(\varepsilon^2 - 4\varepsilon + 1) \ge 0$ for
$\varepsilon \ge 2 - \sqrt3$; for $k \ge 2$, $2(1-\varepsilon)^{2k} \le 2(4 - 2\sqrt3)^2 < 0.58$. So the logarithm is positive and $W < 0$.
\end{proof}

\begin{lemma}{A single turning point for $p < 4/3$}{U}
For $1 < m < 2$ (i.e.\ $1 < p < 4/3$), $\Psi_m$ is strictly increasing on $(0, \pi/2)$. Consequently, for every $\lambda \in (0, 1)$, $K_f$ is
either strictly decreasing on $(0, \pi)$, or, for some $\theta_\lambda\in(0,\pi)$, strictly increasing on $(0, \theta_\lambda]$ and strictly decreasing on $[\theta_\lambda, \pi)$.
\end{lemma}
\begin{proof}
Let $t=\sin^2\omega$ and $Y_m(t)=\cos(2m\omega)$. Since $(dt/d\omega)^2=4t(1-t)$ and $d^2t/d\omega^2=2-4t$, the equation $d^2Y_m/d\omega^2+4m^2Y_m=0$ becomes
\[
 t(1-t)Y_m''+(\tfrac12-t)Y_m'+m^2Y_m=0.
\]
Since $\cos(2m\omega)$ is even in $\omega$, it is an analytic function of $\omega^2$, and so of $t=\sin^2\omega$, near $0$. Writing $Y_m=\sum_{n\ge0}y_nt^n$ gives $y_0=1$ and
\[
 y_{n+1}=\frac{n^2-m^2}{(n+1)(n+\tfrac12)}y_n.
\]
The resulting series has radius of convergence at least $1$; both $\sum_n y_n\sin^{2n}\omega$ and $\cos(2m\omega)$ are analytic for $|\omega|<\pi/2$ and agree near $0$, so they agree on $(-\pi/2,\pi/2)$. This gives
\[
\sin^2(m\omega)=\tfrac12(1-Y_m(t))=\sum_{n\ge1}\frac{2^{2n-1}m^2\prod_{j=1}^{n-1}(j^2-m^2)}{(2n)!}t^n.
\]
Consequently
\[ \Psi_m(\omega) = \frac{m^2 t - \sin^2(m\omega)}{t^2} = \sum_{n \ge 0} \beta_n t^n , \qquad
   \beta_n = \frac{2^{2n+3}\, m^2 (m^2 - 1) \prod_{j=2}^{n+1} (j^2 - m^2)}{(2n+4)!} . \]
For $1 < m < 2$ every factor is positive, so $\Psi_m$ is a power series in $t$ with positive coefficients, and $t$ increases on
$(0,\pi/2)\supset(0,\pi/(m+1))$. By Lemma~\ref{lem:onevar}, the set on which $K_f$ increases is an initial interval.
At $\omega_e=\pi/(m+1)$, $\sin(m\omega_e)=\sin\omega_e$, so
\[
\Psi_m(\omega_e)=\frac{m^2-1}{\sin^2\omega_e}>m^2-1>\frac{4(m^2-1)\lambda}{(1+\lambda)^2}.
\]
Thus $K_f$ decreases near $\theta=\pi$, which gives the dichotomy.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:C1} and~\ref{thm:B}}\label{subsec:proofsC1B}
\begin{proposition}{Reduction}{red}
Let $1 < p < 2$ and $\lambda \in [-1, 1)$. If $K_f$ is strictly decreasing on $(0, \pi)$, then $\mathcal{D}_C \ge 0$ on $\mathbb{C}$, with equality only at
$z_*$ and $\bar z_*$.
\end{proposition}
\begin{proof}
As $K_f(\theta_0) = K$, by \eqref{eq:dPhi} the function $\Lambda$ decreases strictly on $(0, \theta_0]$ and increases strictly on
$[\theta_0, \pi)$. So $\Lambda(\theta) > \Lambda(\theta_0) = 0$ for $\theta \ne \theta_0$, the limit $\Lambda(0^+)$ exists and is positive, and $\Phi(\rho_0) =
(1-\lambda)^p\Lambda(0^+) > 0$, since $w(\theta) \to \rho_0$ and $\Phi$ is continuous.

Let $I := [0, \rho_0]$ if $\lambda \le 0$ and $I := [\sqrt\lambda, \rho_0]$ if $\lambda > 0$. In the interior of $I$,
$Q_{\mathbb{R}} := Q(\rho) = (\rho - \lambda)(1 - \rho) > 0$ and
\[ \Phi'(\rho) = -(1-\lambda)^p p\rho^{p-1} - Kq Q_{\mathbb{R}}^{q-1}(1 + \lambda - 2\rho) = qQ_{\mathbb{R}}^{q-1}(2\rho - 1 - \lambda)\big[K - K_{\mathbb{R}}(\rho)\big] ,
   \ \ K_{\mathbb{R}} := \frac{2(1-\lambda)^p\rho^{p-1}Q_{\mathbb{R}}^{1-q}}{2\rho - 1 - \lambda} . \]
For $\rho \le \rho_1 := (1+\lambda)/2$ both terms of the middle expression are $\le 0$, the first $< 0$. On $(\rho_1, 1)$, $(\log K_{\mathbb{R}})' =
[\varepsilon/\rho - 2/(2\rho - 1 - \lambda)] - (1-q)(2\rho - 1 - \lambda)/Q_{\mathbb{R}} < 0$, since $\varepsilon(2\rho - 1 - \lambda) < 2\rho$. Suppose
$\rho_0 > \rho_1$. As $\theta \to 0^+$, we have $w(\theta) \to \rho_0$, $\operatorname{Re} v > 0$ and $K - K_f(\theta) < 0$, so $\operatorname{Re}\nabla\Phi(w(\theta))
< 0$. Since $\Phi$ is $C^1$ near $\rho_0$ (because $Q_{\mathbb{R}}(\rho_0) > 0$), it follows that $\Phi'(\rho_0) \le 0$, i.e.\ $K_{\mathbb{R}}(\rho_0) \ge K$; hence $K_{\mathbb{R}} > K$
and $\Phi' < 0$ on $(\rho_1, \rho_0)$. Thus $\Phi' < 0$ in the interior of $I$ (for $\lambda = -1$, $I = \{0\}$) and $\Phi$ is continuous on $I$, so $\Phi \ge \Phi(\rho_0) > 0$ on $I$.

Now let $\rho \ge 0$, and $\rho \ge \sqrt\lambda$ if $\lambda > 0$. If $\rho > \rho_0$, \eqref{eq:circ} and (E3) give
$\min_{|w| = \rho}\Phi = (1-\lambda)^p\Lambda(\theta)$ with $\rho(\theta) = \rho$: this is nonnegative, and it vanishes only for $\rho = C$, at $w(\theta_0)$ and
$\overline{w(\theta_0)}$. If $\rho \in I$, the minimum is $\Phi(\rho) > 0$ by (E3) and the bound on $I$ just proved. By \eqref{eq:mob}, $\mathcal{D}_C \ge 0$ on $\mathbb{C} \setminus \{-1\}$ (on
$\{|z| \le 1/\sqrt\lambda\} \setminus \{-1\}$ if $\lambda > 0$), with zeros only at $z_*$ and $\bar z_*$.

At the point $z=-1$, continuity gives $\mathcal{D}_C(-1) \ge 0$. As $C^p|1+z|^p - |1 + \lambda z|^p$ is $C^1$ ($p > 1$) and $\operatorname{Re}(-1 + iy)^q =
\cos(q\pi) + q\sin(q\pi)|y| + O(y^2)$, $\mathcal{D}_C(-1 + iy) = \mathcal{D}_C(-1) + cy - Kq\sin(q\pi)|y| + o(y)$ for some real $c$; so $-1$ is not a local minimum. If $\mathcal{D}_C(-1)$ were $0$, then $-1$ would be a minimum, since $\mathcal{D}_C\ge0$; hence $\mathcal{D}_C(-1)>0$.

For $\lambda>0$, Lemma~\ref{lem:I} extends $\mathcal{D}_C \ge 0$ from $\{|z| \le 1/\sqrt\lambda\}$ to $\mathbb{C}$, without new zeros.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C1}] Let $1 < p < 2$. For $\lambda \in (-1, 0]$, $K_f$ is strictly decreasing by Lemma~\ref{lem:Bneg}. For $\lambda = -1$,
$R \equiv 1$, $B = 4\sin^2(\theta/2)$, $Y = 4\cos(\theta/2)\sin(\varepsilon\theta/2)$, and \eqref{eq:Kfz} gives $K_f =
2^p\sin^{\varepsilon}(\theta/2)/\sin(\varepsilon\theta/2)$, with $(\log K_f)' = (\varepsilon/2)[\cot(\theta/2) - \cot(\varepsilon\theta/2)] < 0$.
Propositions~\ref{prop:red} and~\ref{prop:Q} give $\|\Pp + \lambda\Pm\|_p = \GK_p(\lambda)$, with equality in $(*)$ only at $z_*$ and $\bar z_*$. For
$p > 2$ use $N_p(\lambda) = N_{p'}(\lambda)$ and $\GK_p = \GK_{p'}$ (Section~\ref{subsec:GK}); for $p = 2$ both sides are $\max(1, |\lambda|)$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:B}] We first prove (a) for $3 - \sqrt3 \le p \le 3 + \sqrt3$. Let $3 - \sqrt3 \le p < 2$. For $\lambda \in (-1, 1)$, $K_f$ is strictly decreasing by Lemma~\ref{lem:Bplus}, and
Propositions~\ref{prop:red} and~\ref{prop:Q} give $N_p(\lambda) = \GK_p(\lambda)$; the case $\lambda = -1$ is covered by Theorem~\ref{thm:C1}, and $\lambda = 1$ is trivial
($\Pp + \Pm = I$, $\GK_p(1) = 1$). For $|\lambda| > 1$, $N_p(\lambda) = |\lambda| N_p(1/\lambda)$ (Section~\ref{sec:intro}) and $\GK_p(\lambda) =
|\lambda|\GK_p(1/\lambda)$ (in \eqref{eq:GK}, $\lambda \mapsto 1/\lambda$ amounts to $X \mapsto X/\lambda^2$). Duality covers $2 < p \le 3 + \sqrt3
= (3 - \sqrt3)'$, and $p = 2$ is trivial. Part (a) for $p_0 \le p < 3 - \sqrt3$ (and, by duality, $3 + \sqrt3 < p \le p_0'$) is
Proposition~\ref{prop:strip} in Section~\ref{sec:strip}; part (b) is Proposition~\ref{prop:F} and duality. Part~(c) follows from (a) and Theorem~\ref{thm:A}.
\end{proof}

%% file: sec5e_cstar.tex
\subsection{An exact criterion for positive ratios}\label{subsec:Cstar}
\noindent\emph{Proof of Theorem~\ref{thm:Cstar}.} Let $1 < p < 2$ and $0 < \lambda < 1$. Recall from Section~\ref{subsec:Kf} that the function $\Lambda(\theta)=\mathcal{D}_C(z_\theta)/|1+z_\theta|^p$ satisfies $\Lambda'(\theta) = c(\theta)\,(K - K_f(\theta))$ with $c(\theta) > 0$, $\Lambda(\theta_0) = 0$ and $K_f(\theta_0) = K$.

\emph{``If''.} Assume $h(\lambda, p) \ge 0$ and $\lambda < \lambda_{\mathrm{loc}}(p)$. By Lemma~\ref{lem:Pc}(b), the left side of \eqref{eq:localfail} is less than $1$. We first show that $K_f'(\theta_0)<0$. At $\theta=\theta_0$ we have $m\omega=q\theta_0=\pi/2$ and $\sin\omega=c_0$, so $\Psi_m(\omega)=(m^2c_0^2-1)/c_0^4$. Since $m^2/(m^2-1)=pp'/4$ and $1/(m^2-1)=pp'/4-1$,
\[ \frac{\Psi_m(\omega)}{m^2-1}=\frac{1-(pp'/4)s_0^2}{c_0^4} , \]
so $\Psi_m(\omega)>4(m^2-1)\lambda/(1+\lambda)^2$ is equivalent to $(pp'/4)s_0^2+4\lambda c_0^4/(1+\lambda)^2<1$. Lemma~\ref{lem:onevar} therefore gives $K_f'(\theta_0)<0$.
\par Since $3-\sqrt3<4/3$, Lemma~\ref{lem:U} (for $p<4/3$) and Lemma~\ref{lem:Bplus} (for $p\ge3-\sqrt3$)
together cover $1<p<2$. They show that $K_f$ is either decreasing, or increasing on $(0,\theta_\lambda]$ and decreasing afterwards; in the second case
$\theta_\lambda < \theta_0$, because $K_f'(\theta_0)<0$ whereas $K_f'\ge0$ on $(0,\theta_\lambda]$. Hence $\{K_f < K\} = (0, \theta_a) \cup (\theta_0, \pi)$ for some $\theta_a \in [0, \theta_0)$, so $\Lambda$ increases on
$(0, \theta_a)$, decreases to $\Lambda(\theta_0) = 0$ on $(\theta_a, \theta_0)$, and increases on $(\theta_0, \pi)$. Thus
$\Lambda \ge \min(\Lambda(0^+), 0)$ and $\Lambda > 0$ away from $\theta_0$ unless $\Lambda(0^+) < 0$.
\par But $\Lambda(0^+) =
\Phi(\rho_0)/(1-\lambda)^p$ with $\rho_0$ real, i.e.\ a value of $\mathcal{D}_C/|1+z|^p$ on the positive axis, which is $\ge 0$ because $h\ge0$ means $\mathcal{D}_C(x)\ge0$ for every $x>0$. On a circle $|w| = \rho > \rho_0$ the minimum of $\Phi$ is attained at
the critical point (Lemma~\ref{lem:A}, (E3)) and equals $(1-\lambda)^p \Lambda(\theta(\rho)) \ge 0$. For $\sqrt\lambda\le\rho\le\rho_0$, by (E3) the minimum of $\Phi$ on $|w|=\rho$ is attained at $w=\rho$. These points form the real
segment $[\sqrt\lambda,\rho_0]$ and correspond to positive $z=(1-w)/(w-\lambda)$, so $h\ge0$ gives $\Phi\ge0$ on these circles; Lemma~\ref{lem:I} treats $|w|<\sqrt\lambda$. So $(*)$ holds (at $z=-1$ by continuity), and
Proposition~\ref{prop:Q} gives $\|\Pp + \lambda\Pm\|_p = \GK_p(\lambda)$.

\emph{``Only if''.} If $h(\lambda, p) < 0$, then $(*)$ fails on the positive axis and the norm exceeds $\GK$ (Proposition~\ref{prop:Q}). If $\lambda >
\lambda_{\mathrm{loc}}(p)$, Theorem~\ref{thm:L} gives the same. At $\lambda = \lambda_{\mathrm{loc}}(p)$ ($1 < p < p_c$), $h < 0$ by Proposition~\ref{prop:edge}, so again the norm exceeds $\GK$. \qed

%% file: sec5f_strip.tex
\subsection{\texorpdfstring{The exponents $p_0 \le p < 3 - \sqrt3$}{The exponents p0 <= p < 3 - sqrt3}}\label{sec:strip}
By Theorem~\ref{thm:Cstar}, for $p_c \le p < 2$ (where $\lambda_{\mathrm{loc}} = 1$) the bound is sharp at $\lambda \in (0,1)$ exactly when
$h(\lambda, p) \ge 0$. We prove that $h(\lambda,p)>0$ for every $\lambda \in (0, 1)$ when $p_0 \le p < 3 - \sqrt3$.

Put $\delta = 1 - \lambda$ and $\rho = 1 - s\delta$ with $s \in (0,1)$. The exact relations in the proof of
Proposition~\ref{prop:F} give $Q(\rho) = s(1-s)\delta^2$ and $h = \delta \min_{0<s<1} g(\delta, s)$, where
\[ g(\delta, s) := \frac{Z_1(\delta) + s\,\psi_p(s\delta)}{(s(1-s))^q} - k(\delta), \qquad Z_1 := \frac{C^p - 1}{\delta}, \]
\[ \psi_p(x) := \frac{1 - (1-x)^p}{x}, \qquad k := \frac{K}{\delta} = 2C s_0^{p-2} c_0^{1-q}(C^2 + \lambda)^{q-1}, \]
and $C = C(\delta)$ is the root near $1$ of $s_0 C^2 - \delta C - s_0(1 - \delta) = 0$; the identity
\[ Z_1 = \frac{C^p - 1}{C - 1}\cdot\frac{C - s_0}{s_0(C+1)} \]
involves no division by $\delta$. All of these are real-analytic near $\delta=0$. Lemma~\ref{lem:J} also uses these functions for $\delta<0$, through their analytic continuations; there $C(\delta)$ is still the root near $1$, not $\GK_p(1-\delta)$. At $\delta = 0$,
$g(0, s) = p(A + s)/(s(1-s))^q - 2^q s_0^{p-2} c_0^{1-q}$, whose minimum over $s$ is $\Omega(p)$, attained only at $s_*$.

\begin{lemma}{The involution $\lambda \mapsto 1/\lambda$}{J}
Let $\delta^\sharp = -\delta/(1-\delta)$ (so $1 - \delta^\sharp = 1/\lambda$), $s^\sharp = s(1-\delta)/(1 - s\delta)$ and $\Theta(\delta) = (1-\delta)^{q-1}C(\delta)^p$. Then
$C(\delta)C(\delta^\sharp) = 1$ and $g(\delta, s) = \Theta(\delta)\,g(\delta^\sharp, s^\sharp)$. Consequently, in the coordinates $\lambda = e^{-\eta}$, $\rho = e^{-\sigma\eta}$,
the function $\Xi(\eta, \sigma) := g/V$, $V := e^{(1-q)\eta/2}C^{p/2}$, is even in $\eta$ for each $\sigma \in (0,1)$.
\end{lemma}
\begin{proof}
The number $D := 1/C(\delta^\sharp)$ solves $s_0 D^2 - \delta D - s_0(1-\delta) = 0$ (divide the equation of $C(\delta^\sharp)$ by $C(\delta^\sharp)^2$ and multiply by
$1 - \delta$, using $\delta^\sharp(1-\delta) = -\delta$); the other root is negative, so $D = C(\delta)$. Next, $1 - s^\sharp\delta^\sharp = 1/\rho$,
$s^\sharp(1-s^\sharp) = \lambda s(1-s)/\rho^2$ and $\delta = -\lambda\delta^\sharp$, so $C^p - \rho^p = -C^p\rho^p\big(C(\delta^\sharp)^p - (1/\rho)^p\big)$ and
the powers of $\rho$ cancel ($p = 2q$): the first term of $g$ is $\Theta(\delta)$ times its value at $(\delta^\sharp, s^\sharp)$. Also
$C(\delta^\sharp)^2 + 1/\lambda = (C^2 + \lambda)/(C^2\lambda)$ gives $k(\delta) = C^{2q}\lambda^{q-1}k(\delta^\sharp) = \Theta(\delta)\,k(\delta^\sharp)$.
In the coordinates $(\eta, \sigma)$ the involution is $(\eta, \sigma) \mapsto (-\eta, \sigma)$ and $\Theta(\delta) = V(\eta)/V(-\eta)$, so
$\Xi$ is even.
\end{proof}

\begin{proposition}{The remaining exponent strip}{strip}
Let $p_0 \le p \le 1.268$ and $0 < \lambda < 1$. Then $h(\lambda, p) > 0$. Hence $\|\Pp + \lambda\Pm\|_p = \GK_p(\lambda)$ for every real
$\lambda$ when $p_0 \le p < 3 - \sqrt3$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:F}, $\Omega < 0$ on $(1, 1.2336025]$; interval arithmetic gives $\Omega' > 0$ on
$[1.2336025,1.2336027]$ and $\Omega>0$ on $[1.2336027,1.268]$, with the computational record in Appendix~\ref{app:certificates}. Hence $p_0$ is the only zero of $\Omega$ in $(1,1.268]$, and $\Omega\ge0$ on $[p_0,1.268]$.

\emph{Case 1: $p \in [p_0, 1.2341027]$, $0 < \delta \le 0.05$.} At $p=p_0$, $\delta=0$ and $s=s_*$, the limiting minimum is $\Omega(p_0)=0$, so $g$ has no positive lower bound near this point, and we expand in $\eta$ instead. By Lemma~\ref{lem:J}, $\partial_\eta\Xi(0, \sigma) = \partial_\eta^3\Xi(0, \sigma) = 0$, so for
$0 < \eta \le \eta_1 := -\log 0.95$,
\[ \Xi(\eta, \sigma) = \Xi(0, \sigma) + e_2(\sigma)\eta^2 + c_4(\xi, \sigma)\eta^4, \qquad \xi \in (0, \eta). \]
Here $e_2(\sigma)=\tfrac12\partial_\eta^2\Xi(0,\sigma)$ and $c_4=\tfrac1{24}\partial_\eta^4\Xi$. Near $(p_0,s_*)$, where $\Xi(0,\sigma)$ is close to $0$, positivity must come from the term $e_2(\sigma)\eta^2$.

Also $\Xi(0, \sigma) = g(0, \sigma) \ge \Omega(p) \ge 0$. With $\tau_4 := \eta_1^2 \sup_{[0, \eta_1]}|c_4|$, every $(\sigma, p)$ cell
satisfies either $e_2 > \tau_4$ (then $\Xi > \Xi(0,\sigma) \ge 0$) or $\Xi(0,\sigma) > \eta_1^2(\max(0, -e_2) + \tau_4)$ (then $\Xi > 0$).
The quotients are evaluated without division by $\eta$ through the entire function
$E(z) = (1 - e^{-z})/z$: $\delta = \eta E(\eta)$, $s = \sigma E(\sigma\eta)/E(\eta)$,
$1 - s = e^{-\sigma\eta}(1-\sigma)E((1-\sigma)\eta)/E(\eta)$, $s\psi_p(s\delta) = p\sigma E(p\sigma\eta)/E(\eta)$,
$(C^p - 1)/(C - 1) = p\,E(-pL)/E(-L)$ with $L = \log C$.
The bound $\tau_4$ comes from power series centered on subintervals of $[0, \eta_1]$, and $e_2$, $\Xi(0,\sigma)$ from the
series at $\eta = 0$ ($\sigma \in [0.045, 0.95]$, which covers $s \in [0.05, 0.95]$ since
$sE(\eta)\le\sigma\le s$). Indeed, $\sigma=-\log(1-s\delta)/\eta\ge s\delta/\eta=sE(\eta)$ by $-\log(1-x)\ge x$, whereas concavity gives $\log(1-s\delta)\ge s\log(1-\delta)=-s\eta$, hence $\sigma\le s$. After bisection one of the two alternatives holds on every final cell, with $\tau_4\le0.0191$; Appendix~\ref{app:certificates} gives the numbers of cells.
Near the ends $s \le 0.05$ and $s \ge 0.95$ we have $g \ge Z_1/0.05^q - k$ and
$g \ge (Z_1 + 0.95)/0.05^q - k$, respectively (as $\psi_p \ge 1$), and interval arithmetic shows that, for $(p,\delta)$ in the range of Case~1, these lower bounds exceed $0.2920$ and $6.320$.

\emph{Case 2: $\delta \ge 0.05$ or $p \ge 1.2341027$.} Here we use interval arithmetic on boxes in $(p, \delta, s)$, with the same treatment of
the ends in $s$ and of $\delta = 0$ (the binomial series of $((1+v)^p - 1)/v$ with a rigorous tail); the value $\delta = 1$ ($\lambda = 0$)
is included in the boxes. A mean-value form proves $g>0$ on boxes with $0.05\le s\le0.95$, and the bounds at the ends in $s$ prove it on rectangles in $(p,\delta)$ for $s\le0.05$ and $s\ge0.95$.
The repository~\cite{Support} also contains independent programs that check these inequalities.

For $p_0\le p<3-\sqrt3$ we have $p>p_c$, so $\lambda_{\mathrm{loc}}=1$ and Theorem~\ref{thm:Cstar} turns $h>0$ into equality for $0<\lambda<1$.
For $\lambda\in[-1,0]$ use Theorem~\ref{thm:C1}; $\lambda=1$ is trivial, and $|\lambda|>1$ follows from reciprocal symmetry. So the bound is sharp for every real ratio when $p_0\le p<3-\sqrt3$.
\end{proof}

%% file: endpoint_estimate.tex
\begin{lemma}{Endpoint estimate}{endpoint}
For $1<p\le1+10^{-6}$, $h(\lambda_{\mathrm{loc}}(p),p)<-1.88$.
\end{lemma}
\begin{proof}
Let $1<p\le1+10^{-6}$, $a=\pi/p'$, and $\bar a=3.2\times10^{-6}$; then $0<a<\bar a$,
$s_0=\sin a=\sin(\pi/p)$ and $c_0=\cos a=-\cos(\pi/p)$. Put
\[
d^2=\frac{s_0^2}{c_0^4}\left(\frac{p\pi}{4a}-1-c_0^2\right),\qquad
\lambda=\frac{1-d}{1+d},\qquad \delta=1-\lambda=\frac{2d}{1+d},\qquad Q_A=\frac{\delta}{s_0}.
\]
Here $\lambda=\lambda_{\mathrm{loc}}(p)$. Since $p=\pi/(\pi-a)$,
\[
p-1\le a/3,\quad a-a^3/6\le s_0\le a,\quad 1-a^2/2\le c_0\le1,
\quad \frac{\pi a}{4}(1-3a)\le d^2\le\frac{\pi a}{4}(1+a).
\]
For the last enclosure, its lower bound follows by using
$s_0^2\ge a^2(1-a^2/3)$ and $p\pi/(4a)-1-c_0^2\ge\pi/(4a)-2$;
the upper bound follows from $c_0^{-4}\le1+3a^2$ and
$(1+a/3)(1+3a^2)\le1+a$ on this interval.
These bounds imply
\[
\sqrt a\le \delta\le1.8\sqrt a,\qquad a^{-1/2}\le Q_A\le2a^{-1/2},\qquad 2d\le1.8\sqrt a.
\]
Write $C=\GK_p(\lambda)$. Equation~\eqref{eq:GKreal}, a quadratic in $C$, gives
$C=(Q_A+\sqrt{Q_A^2+4\lambda})/2$, hence $C^2\le Q_A^2+2$ and $C\le Q_A+Q_A^{-1}\le2Q_A$.
Inequality~\eqref{eq:edgeaxis} with $\vartheta=1/2$, that is, $\rho=(1+\lambda)/2$, gives
\[
h(\lambda,p)\le U_1-U_2-K,\qquad U_1=(2C)^p,\qquad U_2=(2\rho)^p.
\]
With $x=(p-1)\log(2C)$, we have $0\le x\le(a/3)\log(8/\sqrt a)<1$.
The estimate $e^x\le1+2x$ therefore yields
\[
U_1\le2Q_A+\frac2{Q_A}+\frac83Q_Aa\log\frac8{\sqrt a},\qquad
U_2\ge2\rho=\frac2{1+d}\ge2-2d.
\]
For the lower bound on $K$, let $r$ be the contact modulus and put
$v=r-\lambda/r=\sqrt{\delta^2+4\lambda s_0^2}/c_0$.
The contact equation $r+\lambda/r=(1+\lambda)/c_0$ implies
\[
\frac1{c_0}\le r\le\frac{1+s_0^2/\delta}{c_0},\qquad
v\le\frac{\delta(1+2s_0^2/\delta^2)}{c_0},\qquad |re^{i\pi/p}+\lambda|\ge r-\lambda\ge \delta.
\]
Write $G=\mathcal P(e^{pL}-1)$ with $\mathcal P=|\zeta+\lambda|^p$ and $L=\log C-\log|w|$, as in the proof of Theorem~\ref{thm:L}. At the contact $L=0$, so $e^{qy_*}\partial_t\Gamma_C=G_t=p\mathcal P L_t$, and $L_t=-\delta/(s_0v)$ by \eqref{eq:contactvalues}; so $\partial_t\Gamma_C=-p r^{-q}|\zeta_*+\lambda|^p\delta/(s_0v)$. With $K=-\partial_t\Gamma_C/q$ from Section~\ref{subsec:contact}, $q=p/2<1$ and $Q_A=\delta/s_0$, this yields
\[
K=2Q_A\,r^{-q}\frac{|re^{i\pi/p}+\lambda|^p}{v}
\ge2Q_A\frac{c_0^2\delta^{p-1}}{(1+s_0^2/\delta)(1+2s_0^2/\delta^2)}
\ge2Q_A(1-E_K),
\]
where
\[
E_K=(p-1)\log(1/\delta)+a^2+\frac{s_0^2}{\delta}+\frac{2s_0^2}{\delta^2}
\le\frac a6\log\frac1a+a^2+a^{3/2}+2a.
\]
In the second lower bound for $K$ we used $\delta^{p-1}\ge1-(p-1)\log(1/\delta)$,
$c_0^2\ge1-a^2$, and $(1+u)^{-1}\ge1-u$ for $u\ge0$; all the subtracted terms are less than one here.
Combining the bounds gives
\[
h(\lambda_{\mathrm{loc}}(p),p)\le-2+R(a),\qquad
R(a)=\sqrt a\left[2+\frac{16}3\log\frac8{\sqrt a}+1.8+\frac23\log\frac1a+8+4\sqrt a+4a\right].
\]
Every term in $R$ is increasing on $(0,\bar a]$: in particular $\sqrt a\log(1/a)$ increases for $a<e^{-2}$.
Finally $\sqrt{\bar a}<0.001789$, $\log(8/\sqrt{\bar a})<8.5$, and $\log(1/\bar a)<12.66$ give $R(\bar a)<0.12$.
Thus $h(\lambda_{\mathrm{loc}}(p),p)<-1.88$ throughout the endpoint interval.
\end{proof}

%% file: calculation_certificates.tex
\section{Interval-arithmetic verifications}\label{app:certificates}
This appendix records the interval calculations used in the proof of Theorem~\ref{thm:classification} and lists their domains in Table~\ref{tab:verification}. The interval calculations use outward-rounded real balls. Let $f$ be an explicitly defined real function. If the enclosure of $f$ on a box $B$ lies in $(0,\infty)$, then $f>0$ on $B$. Boxes on which the enclosure does not give the required sign are bisected, and a calculation succeeds only when every box is certified. Removable quotients are evaluated by the power series and mean-value formulas described in the corresponding proofs, with rigorous remainder bounds. In the calculations of Table~\ref{tab:verification}, floating-point optimization is used only to propose rational test points for the positive-axis test; those points are then checked by interval arithmetic.

The symbols $h,g,\delta,s$ refer to the rescaled positive-axis formulas in Proposition~\ref{prop:edge} and Section~\ref{sec:strip}; the two formulas for $g$ coincide (in Section~\ref{sec:strip} the argument $p$ is suppressed). For case~(c) of the proof of Proposition~\ref{prop:edge} put $s_f=1371/5000$ and $g_f(p,\delta)=g(\delta,p,s_f)$. Write $p_0^-=1.2336025$, $p_0^+=1.2336027$ and $p_1=1.2341027$.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.17\textwidth}}
\toprule
Quantity & Domain & Verified conclusion & Precision; size \\
\midrule
$\Omega$ (Prop.~\ref{prop:F}) & $p\in[1.001,p_0^-]$ & $\Omega<0$ & 120 bits; 141 cells \\
$\Omega',\Omega$ (Prop.~\ref{prop:strip}) & $p\in[p_0^-,p_0^+]$, respectively $[p_0^+,1.268]$ & $\Omega'>0$, respectively $\Omega>0$ & 120 bits; 1 cell and 35 cells \\
$\mathcal F,\mathcal F'$ (Lemma~\ref{lem:Pc}) & $p\in[1.000001,1.2134]$, $[1.2136,1.5]$ and $[1.2134,1.2136]$ & $\mathcal F>0$, $\mathcal F<0$ and $\mathcal F'<0$, respectively & 192 bits; 12 cells, 13 cells and 1 cell \\
Root of $\mathcal F$ (Lemma~\ref{lem:Pc}) & the two points $1.213490304$ and $1.213490305$ & $\mathcal F(1.213490304)>0>\mathcal F(1.213490305)$ & 192 bits; 2 points \\
$h(\lambda_{\mathrm{loc}}(p),p)$ (Prop.~\ref{prop:edge}) & $p\in[1.000001,1.2134]$ & $(C^p-\rho^p)/(\vartheta(1-\vartheta))^q-K<0$ at $\lambda=\lambda_{\mathrm{loc}}(p)$, $\rho=\lambda+\vartheta(1-\lambda)$, one rational $\vartheta$ per cell; hence $h(\lambda_{\mathrm{loc}}(p),p)<0$ by \eqref{eq:edgeaxis} & 192 bits; 17785 cells \\
$g_f$ (Prop.~\ref{prop:edge}) & $(p,\delta)\in[1.2134,1.2134904]\times[0,0.03]$ & the removable extension of $g_f$ is negative & 160 bits; 1023 cells \\
$T$ (Prop.~\ref{prop:edge}) & $p\in[1.2134,1.2134904]$ & $T(p)\le0.015^2$ & 160 bits; 200 cells \\
$g$, Case~1 (Prop.~\ref{prop:strip}) & $p\in[p_0^-,p_1]$, $0<\delta\le0.05$, $0<s<1$ & $e_2>\tau_4$ or $\Xi(0,\sigma)>\eta_1^2(\max(0,-e_2)+\tau_4)$ on every cell; tail bounds $>0.2920$ and $>6.320$ & 128 bits; 2729 final cells (1929 by the first alternative, 800 by the second), 64 coefficient subintervals \\
$g$, Case~2 (Prop.~\ref{prop:strip}) & $[p_0^-,1.268]\times[0.05,1]\ \cup\ [p_1,1.268]\times[0,0.05]$ in $(p,\delta)$ & $g>0$ for every $0<s<1$ & 120 bits; 13168 mean-value boxes and 714 tail rectangles \\
\bottomrule
\end{tabular}
\caption{Interval domains used in the proof. All decimal endpoints are exact rational numbers, and $1.000001=1+10^{-6}$. The domains of Cases~1 and~2 of Proposition~\ref{prop:strip} share boundary segments and together cover the required region. Here $p_0^-=1.2336025$, $p_0^+=1.2336027$ and $p_1=1.2341027$.}\label{tab:verification}
\end{table}

For $1.2134\le p<p_c$ the rows for $g_f$ and $T$ combine as in case~(c) of the proof of Proposition~\ref{prop:edge}: $0<\delta_{\mathrm{loc}}(p)=1-\lambda_{\mathrm{loc}}(p)\le0.03$, so
$h(\lambda_{\mathrm{loc}}(p),p)\le\delta_{\mathrm{loc}}(p)g_f(p,\delta_{\mathrm{loc}}(p))<0$.

The ends of the ranges are treated analytically: Proposition~\ref{prop:F} covers $1<p\le1.001$ for $\Omega<0$, Lemma~\ref{lem:Pc} covers the ends for $\mathcal F$, and Appendix~\ref{app:endpoint} covers $1<p\le1+10^{-6}$ for case~(b) of the proof of Proposition~\ref{prop:edge}. The Case~1 cells begin at $p_0^-<p_0$, but their conclusion is used only for $p\ge p_0$, where $\Omega(p)\ge0$ by Proposition~\ref{prop:strip}. The tails $s\to0,1$ are covered by the analytic bounds in Section~\ref{sec:strip}.

The interval proofs use Arb ball arithmetic~\cite{Arb} through python-flint~0.9.0 (FLINT~3.6.0)~\cite{FLINT}. The programs, with the exact commands, inputs and outputs, are in the repository~\cite{Support}; it also contains independent programs for the inequalities $\Omega'>0$, $\Omega>0$ and $g>0$, which are not part of the recorded runs.